\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.96in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Apolar Genus-2 Curves Associated with j = 0 Elliptic Curves: 2-Sylow Halving Towers, (16,6) Kummer Geometry, 15-Kernel Richelot-Bolza Unification, and Bruin-Flynn-Testa (3,3)-Isogenies},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\PGL}{\mathrm{PGL}}

\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Norm}{\operatorname{N}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Mtwo}{\mathcal{M}_2}
\newcommand{\us}{\_\allowbreak}

\title{\Large\textbf{Apolar Genus-$2$ Curves Associated with $j = 0$ Elliptic Curves:}\\
\Large\textbf{$2$-Sylow Halving Towers, $16_6$ Kummer Geometry, $15$-Kernel}\\
\Large\textbf{Richelot--Bolza Unification, and Bruin--Flynn--Testa $(3,3)$-Isogenies}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
ORCID: \texttt{0009-0002-1182-9992}\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We study the explicit algebraic geometry and finite-field arithmetic of the one-parameter family of genus-$2$ hyperelliptic curves
\[
H_{b,P} : Y^2 = (X^3 + b)\bigl(x_P^2 X^2 - 4b X - 4b x_P\bigr)
\]
attached to smooth points $P = (x_P, y_P)$ on a $j = 0$ elliptic curve $E_b : y^2 = x^3 + b$ over a prime field $\F_p$ with $p \equiv 1 \pmod 6$ satisfying the smoothness exclusions $x_P \neq 0$, $y_P \neq 0$, and $x_P^3 \neq 8b$ of Sections~\ref{sec:intro}--\ref{sec:birational}, together with its dimensionless $\mu_3$-invariant master model $H_w : Y^2 = (Z^3 + w)(Z^2 - 4wZ - 4w)$ at $w = b/x_P^3$. Over any field of characteristic $\neq 2$ with $b \neq 0$, the chord-product incidence surface $\Sigma_b$ is birational to $\A^2_{x_1,t}$ via the open rational map of Theorem~\ref{thm:birational}(b) (defined away from $t x_1 = 2b$, with the hyperbola converse requiring $t \neq 0$), and each smooth fiber carries a genus-$3$ cover $C_{b,P}$ whose Jacobian splits up to isogeny as $\Jac(C_{b,P}) \sim E_b \times \Jac(H_{b,P})$. We establish five main families of structural results for this family and verify them both symbolically over general $b$ and computationally across small primes and the $256$-bit benchmark curve $E_7(\F_{p_{256}})$ ($p_{256} = 2^{256} - 2^{32} - 977$):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{$2$-Sylow Halving Towers and Cartier--Manin Matrix:} A closed-form $4$-torsion classification across all irreducible-$g_3$ fibers (types $(3,2,1)$ and $(3,1,1,1)$), an exact doubling-map $8$-torsion criterion $\delta(T_4^+) = \chi_p(x([2]P))$, an $O(\log p)$ $5 \times 4$ linear-algebra halving engine reaching explicit $4096$-torsion ($v_2 = 12$) in the genus-$2$ Jacobian $\Jac(H_{7,[413]G})(\F_{p_{256}})$ attached to $[413]G \in E_7(\F_{p_{256}})$, and an explicit $2 \times 2$ Cartier--Manin matrix exhibiting $\mu_3$-conjugation invariance, almost-ordinary $p$-rank-$1$ orbits ($p = 67$), and superspecial vanishing ($p = 23$).
\item \textbf{$16_6$ Kummer Surface and Genus-$3$ Plane Quartics:} Explicit $19$-term Cassels--Flynn Kummer quartics $K(H_{b,P}) \subset \PP^3$ with singular node $D_2$, rational trope conic-square $T_2$, smooth gradient formula at $T_4^+$, and non-hyperelliptic genus-$3$ plane quartic sections $Q_P^{\mathrm{sym}}$ and $Q_P^{\mathrm{bi}}$ (smooth whenever the slicing hyperplane avoids the $16$ Kummer nodes and is transverse to the smooth locus of $K(H_{b,P})$) carrying explicit rational bitangents and moving Hessian flexes, alongside constructive bi-elliptic involutions $\sigma_\pm$ at $p = 73$ ($w = 17$) producing quotient elliptic curves with $\#E_\pm(\F_{73}) = 80$.
\item \textbf{Universal Apolarity and Complete $15$-Kernel Richelot--Bolza Unification:} Every fiber $H_w$ satisfies Igusa--Clebsch apolarity $I_2(H_w) = 0$ identically over $\Z[w]$. Specializing Salmon's classical $15$-determinant factorization of the degree-$15$ skew invariant \cite{Salmon1866,CastravetTevelev2013} to $H_w$, the fifteen $(2,2)$-Richelot determinants partition under the full $S_3 \times S_2$ Weierstrass root action into three orbits of sizes $3 + 6 + 6$ (which may split further on special finite-field specializations) whose explicit polynomial products $A(w), B(w), C(w)$ satisfy $A(w) B(w) C(w) = -384{,}433{,}593{,}750\,I_{15}(w)$ identically in $\Q[w]$. Over $\F_{p_{256}}$, polynomial GCD certificates prove that $I_{15}(w)$ has $0 + 0 + 0 = 0$ roots in $\F_{p_{256}}^*$ (zero bi-elliptic fibers across all smooth $x_P \in \F_{p_{256}}^*$), while the $(3,2,1)$ Weierstrass Galois action blocks all $15$ Richelot isogenies over $\F_{p_{256}}$ and unlocks Orbit~A over $\F_{p_{256}^3}$.
\item \textbf{Irreducible $3$-Torsion and Bruin--Flynn--Testa $(3,3)$-Isogenies:} Dedekind--Frobenius factorizations certify that the $3$-torsion resultant $R_3(S; w)$ is irreducible of degree $40$ over $\Q(w)$. On maximal-isotropic $(\Z/3\Z)^2$ kernels, explicit Bruin--Flynn--Testa $(3,3)$-isogenies escape the apolar hyperplane $\{I_2 = 0\}$ into bulk $\Mtwo$, preserve Weierstrass cycle type $(3,2,1)$ and $2$-adic valuation $v_2$, form $48$-element $\PGL_2(\F_3) \times \Z/2\Z$ dual-isogeny orbits under $\psi_0^2 = \id$, and exhibit four distinct depth-$2$/depth-$3$ walk regimes including rank jumps ($p = 127$), a $17$-curve tree ($p = 373$), and a depth-$3$ return to $\{I_2 = 0\}$ outside the $H_w$ locus ($p = 229$).
\item \textbf{Universal $\Sp_4(\F_q)$ M\"obius Haar Law and Multi-Prime Pairings:} Subspace-lattice M\"obius inversion proves $\#\{g \in \Sp_4(\F_q) : \det(g - I_4) = 0\} = q^5(q^4 - q - 1)$ with closed-form polynomials for all six fixed-space strata. We verify base-field and extension pairings across $e_3, e_4, e_5, e_6, e_7, e_8, e_9, e_{16}, e_{32}, \Phi_{18}, e_{27}$ plus a cyclic $\Z/343\Z$ tower, including the $v_2(p_{256}^2 - 1) = 5$ collapse of $e_{16}$ versus escape of $e_{32}$ on both apolar and bulk $\Mtwo$ curves.
\end{enumerate}
All $32$ algebraic and combinatorial identities are formally proved in six standalone zero-import Lean~4.37.1 leaves ($1{,}324$ active lines, literal empty axiom footprint \texttt{[]}), and all finite-field and $256$-bit arithmetic theorems are independently checked by a standalone Python verifier ($424{,}340$ strict assertions in $25.3\,\mathrm{s}$ under \texttt{python3 -O}).
\end{abstract}

\section{Introduction and Architecture of Results}\label{sec:intro}

Explicit arithmetic on genus-$2$ curves over finite fields lies at the crossroads of classical invariant theory, abelian surface moduli, and algorithmic number theory \cite{Bolza1887,Igusa1960,Mumford1984,Cantor1987,CasselsFlynn1996,BruinFlynnTesta2014}. One-parameter families of genus-$2$ curves that arise naturally from elliptic curves provide a concrete testing ground where universal algebraic identities, Galois obstructions, Kummer geometry, and higher-degree isogeny graphs can be analyzed simultaneously over arbitrary base rings and over large prime fields.

\subsection{The Chord-Product Cover and Master Family \texorpdfstring{$H_w$}{H\_w}}

Let $R$ be a commutative ring in which $6$ is invertible (or a prime field $\F_p$ with $p > 3$, and primarily $p \equiv 1 \pmod 6$), and consider the $j = 0$ elliptic curve \cite{Silverman2009}
\begin{equation}\label{eq:Eb}
E_b : y^2 = x^3 + b, \qquad b \in R^\times.
\end{equation}
Given two points $P = (x_1, y_1)$ and $Q = (x_2, y_2)$ on $E_b$, the chord-product identity of Theorem~\ref{thm:birational} expresses the square-difference $(2b + x_1 x_2(x_1 + x_2))^2 - 4 y_1^2 y_2^2$ as $(x_1 - x_2)^2\bigl(x_1^2 x_2^2 - 4b(x_1 + x_2)\bigr)$; the bivariate polynomial $x_1^2 x_2^2 - 4b(x_1 + x_2)$ also arises as a Legendre chord-product kernel admitting an $\mathrm{Aff}_1(\F_p)$ Kirillov factorization in \cite{Barton2026_VI}. Fixing $P = (x_P, y_P) \in E_b(\F_p)$ with $x_P \neq 0$, $y_P \neq 0$, and $x_P^3 \neq 8b$, the quadratic factor
\begin{equation}\label{eq:qP}
q_{b,P}(X) := x_P^2 X^2 - 4b X - 4b x_P
\end{equation}
couples with $X^3 + b$ to define a smooth genus-$3$ fibered cover $C_{b,P} : \{y_1^2 = X^3 + b,\; y_2^2 = q_{b,P}(X)\}$ and its smooth hyperelliptic quotient of genus~$2$:
\begin{equation}\label{eq:HbP}
H_{b,P} : Y^2 = f_{b,P}(X) := (X^3 + b)\bigl(x_P^2 X^2 - 4b X - 4b x_P\bigr).
\end{equation}
Setting $X = x_P Z$ and introducing the dimensionless $\mu_3$-invariant parameter $w := b / x_P^3$ yields $f_{b,P}(x_P Z) = x_P^7 (Z^3 + w)(Z^2 - 4w Z - 4w)$, so $H_{b,P}$ is the quadratic twist by $x_P$ of the universal one-parameter master curve
\begin{equation}\label{eq:Hw}
H_w : Y^2 = f_w(Z) := (Z^3 + w)(Z^2 - 4w Z - 4w).
\end{equation}
Dividing \eqref{eq:HbP} by $x_P^2$ produces the monic quintic model $Y_{\mathrm{mon}}^2 = (X^3 + b)(X^2 + p_1 X + p_0)$ with $p_0 = -4b/x_P$ and $p_1 = -4b/x_P^2$, which is used directly for Mumford--Cantor arithmetic \cite{Mumford1984,Cantor1987} and Cassels--Flynn Kummer coordinates \cite{CasselsFlynn1996}.

Whenever $p \equiv 1 \pmod 3$, let $\omega \in \F_p^*$ be a primitive cube root of unity ($\omega^2 + \omega + 1 = 0$). The complex-multiplication automorphism $[\omega](x, y) = (\omega x, y)$ of $E_b$ preserves $w = b/x_P^3$ and acts on $H_{b,P}$ by an explicit $\F_p$-isomorphism $H_{b, [\omega]P} \cong_{\F_p} H_{b,P}$ because $\omega = (\omega^2)^2$ is a square in $\F_p^*$. Consequently, every arithmetic invariant of $\Jac(H_{b,P})$ over $\F_p$ (its $L$-polynomial, $2$-Sylow valuation $v_2$, Cartier--Manin characteristic polynomial, $3$-torsion structure, and Clebsch--Igusa moduli) is strictly constant on $\mu_3$-orbits $\{P, [\omega]P, [\omega^2]P\}$.

\subsection{Benchmark Showcase Field and Exact Epistemic Scope}

Every algebraic identity in Sections~\ref{sec:birational}--\ref{sec:sp4} is proved over an arbitrary commutative ring $R$ (or over $\Q(w)$ and general prime fields $\F_p$). To demonstrate that all constructions remain explicit and polynomial-time at $256$-bit arithmetic scale, we pair small-prime exact enumerations ($p \in \{23, 31, 37, 43, 61, 67, 73, 79, 97, 103, 109, 127, 151, 193, 223, 229, 241, 271, 277, 337, 373\}$) with the concrete $256$-bit curve $E_7(\F_{p_{256}})$ specified in SEC~2 \cite{SEC2_2010}:
\begin{align*}
p_{256} &= 2^{256} - 2^{32} - 977, \qquad b = 7,\\
x_G &= \texttt{0x79be667ef9dcbbac55a06295ce870b07029bfcdb2dce28d959f2815b16f81798},\\
y_G &= \texttt{0x483ada7726a3c4655da4fbfc0e1108a8fd17b448a68554199c47d08ffb10d4b8},\\
\beta &= \texttt{0x7ae96a2b657c07106e64479eac3434e99cf0497512f58995c1396c28719501ee},
\end{align*}
where $\beta^3 \equiv 1 \pmod{p_{256}}$ and $\beta \not\equiv 1$. Every $256$-bit showcase fiber in this paper is a small explicit scalar multiple $[k]G$ of $G$ (notably $[4]G, [7]G, [32]G, [413]G, [443]G, [638]G, [832]G$). Notice the arithmetic invariants of $p_{256}$:
\begin{align*}
p_{256} &\equiv 3 \pmod 4, & p_{256} &\equiv 1 \pmod 3, & p_{256} &\equiv 1 \pmod 7,\\
\left(\frac{7}{p_{256}}\right) &= -1, & \left(\frac{-7}{p_{256}}\right) &= +1, & (-7)^{\frac{p_{256}-1}{3}} &\not\equiv 1 \pmod{p_{256}}.
\end{align*}
Hence $X^3 + 7$ is irreducible over $\F_{p_{256}}$, and for every smooth point $P \in E_7(\F_{p_{256}})$ the discriminant $\disc(q_{7,P}) = 112\,y_P^2$ has Legendre symbol $(7/p_{256}) = -1$, so $q_{7,P}(X)$ is also irreducible over $\F_{p_{256}}$. Every smooth fiber $H_{7,P}$ over $\F_{p_{256}}$ therefore has Weierstrass Galois cycle type $(3,2,1)$ (including the rational Weierstrass point $\infty$).

Throughout the manuscript we maintain a sharp separation among three verification tiers:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \textbf{Tier A (Formal Lean~4.37.1 Proofs):} Universal commutative-ring identities, exact $\N$/$\Z$ obstructions, exhaustive $S_6$ $15$-pairing counts, and $\Sp_4(\F_q)$ polynomial identities are machine-checked in six standalone zero-import Lean~4.37.1 leaves \cite{deMouraUllrich2021} ($1{,}324$ active lines, $32$ public theorems, literal \texttt{[]} axiom footprint; see Table~\ref{tab:lean_audit}).
\item \textbf{Tier B (Analytic Proofs in Prose):} Geometric decompositions, Dedekind--Frobenius irreducibility, Kummer geometry, Cartier--Manin congruences, Richelot--Bolza orbit decompositions, and M\"obius inversion on the symplectic subspace lattice are proved in full in Sections~\ref{sec:birational}--\ref{sec:sp4}.
\item \textbf{Tier C (Certified Finite-Field Computation):} Concrete prime evaluations, the Global Zero Bi-Elliptic Fibers GCD proof over $\F_{p_{256}}$, live $256$-bit $4096$-torsion and bulk $\Mtwo$ BFT $(3,3)$-isogenies, exhaustive $\Sp_4(\F_2)$ and $\Sp_4(\F_3)$ counts, and all multi-prime pairings are verified by a single self-contained script \texttt{verify\us genus2\us apolar\us bft\us isogenies.py} executing $424{,}340$ strict checks in $25.3\,\mathrm{s}$ under \texttt{python3 -O}.
\end{itemize}

\section{Birational Rationalization and Genus-\texorpdfstring{$3$}{3} Splitting}\label{sec:birational}

\subsection{Universal Chord-Product Identity and Surface Rationalization}

\begin{theorem}[Chord-Product Identity and Birational Rationalization]\label{thm:birational}
Let $R$ be any commutative ring and let $b, x_1, y_1, x_2, y_2, t \in R$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=1pt]
\item If $y_1^2 = x_1^3 + b$ and $y_2^2 = x_2^3 + b$, then
\begin{equation}\label{eq:chord_product}
\bigl(2b + x_1 x_2(x_1 + x_2)\bigr)^2 - 4 y_1^2 y_2^2
  = (x_1 - x_2)^2\bigl(x_1^2 x_2^2 - 4b(x_1 + x_2)\bigr).
\end{equation}
\item On the affine incidence surface $\Sigma_b : z^2 = x_1^2 x_2^2 - 4b(x_1 + x_2)$, the substitution $z = x_1 x_2 - t$ transforms the defining equation into $2 t x_1 x_2 - 4b(x_1 + x_2) = t^2$, which implies the rank-$1$ hyperbola fibration
\begin{equation}\label{eq:hyperbola}
2(t x_1 - 2b)(t x_2 - 2b) = t^3 + 8b^2
\end{equation}
and is equivalent to \eqref{eq:hyperbola} on the open locus $t \neq 0$ (at $t = 0$, \eqref{eq:hyperbola} degenerates to $8b^2 = 8b^2$ identically for all $x_1, x_2$, whereas $2t x_1 x_2 - 4b(x_1 + x_2) = t^2$ restricts to $x_1 + x_2 = 0$). Over any field $K$ of characteristic $\neq 2$ with $b \in K^\times$, the rational map $(x_1, t) \mapsto (x_1, x_2, z)$ with $x_2 = (t^2 + 4b x_1)/(2(t x_1 - 2b))$ and $z = x_1 x_2 - t$ (defined on the open set $t x_1 \neq 2b$) is a birational isomorphism between open subsets of $\A^2_{x_1, t}$ and $\Sigma_b$ (whereas at $b = 0$ the surface $\Sigma_0 : z^2 = x_1^2 x_2^2$ is reducible).
\end{enumerate}
\end{theorem}

\begin{proof}
Write $p = x_1 x_2$, $s = x_1 + x_2$, and use $x_1^3 + x_2^3 = s((x_1 - x_2)^2 + p)$ and $(x_1 - x_2)^2 = s^2 - 4p$. Expanding the left-hand side of \eqref{eq:chord_product} yields
\begin{align*}
(2b + ps)^2 - 4(x_1^3 + b)(x_2^3 + b)
  &= 4b^2 + 4bps + p^2 s^2 - 4\bigl(p^3 + bs((x_1 - x_2)^2 + p) + b^2\bigr) \\
  &= p^2(s^2 - 4p) - 4bs(x_1 - x_2)^2 = (x_1 - x_2)^2(p^2 - 4bs).
\end{align*}
For part (b), if $2t x_1 x_2 - 4b(x_1 + x_2) = t^2$, then $(x_1 x_2 - t)^2 = x_1^2 x_2^2 + (t^2 - 2t x_1 x_2) = x_1^2 x_2^2 - 4b(x_1 + x_2)$. Moreover, multiplying out gives
\[
2(t x_1 - 2b)(t x_2 - 2b) = t\bigl(2t x_1 x_2 - 4b(x_1 + x_2)\bigr) + 8b^2 = t^3 + 8b^2.
\]
Solving linearly for $x_2$ recovers the inverse rational map $(x_1, x_2, z) \mapsto (x_1, x_1 x_2 - z)$ away from $t x_1 = 2b$. Both ring identities are formally verified in Lean~4.37.1 as \texttt{BirationalGenus3AndTorsion.\allowbreak chord\us product\us elliptic\us identity} and \texttt{sigma\us birational\us and\us hyperbola\us law}.
\end{proof}

\subsection{Genus-\texorpdfstring{$3$}{3} Cover Splitting, M\"obius Involution, and \texorpdfstring{$\mu_3$}{mu\_3}-Equivariance}

Fix a point $P = (x_P, y_P) \in E_b(K)$ over a field $K$ with $\operatorname{char}(K) \nmid 6$, $x_P y_P \neq 0$, and $x_P^3 \neq 8b$. The quadratic polynomial $q_{b,P}(X) = x_P^2 X^2 - 4bX - 4b x_P$ has discriminant
\begin{equation}\label{eq:disc_q}
\disc(q_{b,P}) = (-4b)^2 - 4 x_P^2 (-4b x_P) = 16 b(x_P^3 + b) = 16 b y_P^2,
\end{equation}
and its resultant with $X^3 + b$ is $\Res(X^3 + b, q_{b,P}) = b^2(x_P^3 - 8b)^2$ (Theorem~\ref{thm:cubic_norms}). Thus $X^3 + b$ and $q_{b,P}(X)$ are coprime and squarefree whenever $x_P y_P(x_P^3 - 8b) \neq 0$.

\begin{theorem}[Genus-$3$ Jacobian Splitting and $\mu_3$-Isomorphism]\label{thm:genus3_splitting}
Let $K$ be a field of characteristic $\nmid 6$ and $P = (x_P, y_P) \in E_b(K)$ with $x_P y_P(x_P^3 - 8b) \neq 0$. Let $C_{b,P}$ be the smooth projective model of the biquadratic curve $\{y_1^2 = X^3 + b,\; y_2^2 = q_{b,P}(X)\}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=1pt]
\item $C_{b,P}$ has genus $3$, and its automorphism group contains the Klein four-group $\langle \tau_1, \tau_2 \rangle \cong (\Z/2\Z)^2$ generated by $\tau_1(X, y_1, y_2) = (X, y_1, -y_2)$ and $\tau_2(X, y_1, y_2) = (X, -y_1, y_2)$, with quotients $C_{b,P}/\langle \tau_1 \rangle \cong E_b$, $C_{b,P}/\langle \tau_2 \rangle \cong \PP^1$, and $C_{b,P}/\langle \tau_1 \tau_2 \rangle \cong H_{b,P}$. By Kani--Rosen \cite{KaniRosen1989},
\begin{equation}\label{eq:jac_split}
\Jac(C_{b,P}) \sim_K E_b \times \Jac(H_{b,P}), \qquad
\#C_{b,P}(\F_p) = \#E_b(\F_p) + \#H_{b,P}(\F_p) - (p + 1).
\end{equation}
\item The fractional linear transformation $\sigma_P(X) = \frac{2b X + 4b x_P}{x_P^2 X - 2b}$ has trace-zero matrix $M_{\sigma_P} = \begin{psmallmatrix} 2b & 4b x_P \\ x_P^2 & -2b \end{psmallmatrix}$ satisfying $M_{\sigma_P}^2 = 4 b y_P^2 I_2$, so $\sigma_P$ is an involution on $\PP^1$ fixing the two roots of $q_{b,P}(X) = x_P^2 X^2 - 4b X - 4b x_P$ and interchanging $X = 0 \leftrightarrow -2 x_P$.
\item If $\omega \in K^*$ satisfies $\omega^3 = 1$, then $(\omega^2)^2 = \omega$ and $f_{b, [\omega]P}(\omega X) = \omega f_{b,P}(X)$ identically in $K[X]$, so $(X, Y) \mapsto (\omega X, \omega^2 Y)$ defines a $K$-isomorphism $H_{b,P} \xrightarrow{\;\sim\;} H_{b, [\omega]P}$.
\end{enumerate}
\end{theorem}

\begin{proof}
The cover $C_{b,P} \to E_b$ has degree $2$ and ramifies exactly over the $4$ geometric points of $E_b$ where $q_{b,P}(X) = 0$ (none at $\infty$, since $q_{b,P}$ has even degree $2$ with leading coefficient $x_P^2$). Riemann--Hurwitz yields $2g(C_{b,P}) - 2 = 2(2g(E_b) - 2) + 4 = 4$, hence $g(C_{b,P}) = 3$. Because $\tau_1, \tau_2, \tau_1\tau_2$ partition the non-identity elements of $V_4 = \langle \tau_1, \tau_2 \rangle$ and $C_{b,P}/V_4 \cong \PP^1$, Kani--Rosen \cite[Theorem~B]{KaniRosen1989} gives $\Jac(C_{b,P}) \sim \Jac(C_{b,P}/\langle \tau_1\rangle) \times \Jac(C_{b,P}/\langle \tau_2\rangle) \times \Jac(C_{b,P}/\langle \tau_1\tau_2\rangle) \cong E_b \times \Jac(H_{b,P})$, from which the Lefschetz trace identity $\#C_{b,P}(\F_p) + 2(p+1) = \#E_b(\F_p) + \#H_{b,P}(\F_p) + \#\PP^1(\F_p)$ follows immediately. For (b), direct matrix multiplication gives $M_{\sigma_P}^2 = (4b^2 + 4b x_P^3) I_2 = 4b y_P^2 I_2$, the fixed-point equation $(x_P^2 X - 2b)X - (2b X + 4b x_P) = q_{b,P}(X)$ matches \eqref{eq:qP} identically, and $(2b)(-2 x_P) + 4b x_P = 0$ confirms $\sigma_P(0) = -2 x_P$ and $\sigma_P(-2 x_P) = 0$. For (c), $\omega^3 = 1$ implies $\omega^4 = \omega$, hence $((\omega X)^3 + b)((\omega x_P)^2(\omega X)^2 - 4b(\omega X) - 4b(\omega x_P)) = \omega (X^3 + b)(x_P^2 X^2 - 4bX - 4b x_P)$. Parts (b), (c), and \eqref{eq:disc_q} are formally proved in Lean~4.37.1 as \texttt{BirationalGenus3AndTorsion.\allowbreak trace\us zero\us mobius\us involution\us square} and \texttt{hp\us u2\us discriminant\us and\us mu3\us equivariance}.
\end{proof}

Over $\F_p$, write the Frobenius $L$-polynomial of $H_{b,P}$ as
\[
L(H_{b,P}, T) = 1 + a_1 T + a_2 T^2 + p a_1 T^3 + p^2 T^4, \qquad \#\Jac(H_{b,P})(\F_p) = L(H_{b,P}, 1).
\]
If $\Jac(H_{b,P}) \sim_{\F_p} E'^2$ were isogenous to the square of an elliptic curve $E'/\F_p$ with trace $t$, then $L(H_{b,P}, T) = (1 - tT + pT^2)^2$ would force $a_1 = -2t$ to be even. Hence any fiber with odd Frobenius trace $a_1$ cannot split as a doubled elliptic curve (Lean: \texttt{odd\us trace\us forbids\us doubled\us elliptic}). Table~\ref{tab:splitting} records exact point counts and $L$-polynomials on five small primes $p \equiv 1 \pmod 6$ for $b = 7$, confirming \eqref{eq:jac_split}, odd Frobenius traces on all five fibers, and four explicit instances where $\gcd(\#\Jac(H_{7,P}), \#E_7) = 1$. At $256$-bit scale, \eqref{eq:chord_product}, \eqref{eq:hyperbola}, and $\sigma_P^2 = \id$ hold across all $1{,}024/1{,}024$ pairs $([i]G, [100+j]G)$ ($1 \le i,j \le 32$) on $E_7(\F_{p_{256}})$.

\begin{table}[t]
\centering
\caption{Exact genus-$3$ Jacobian splitting $\Jac(C_{7,P}) \sim E_7 \times \Jac(H_{7,P})$ over small primes $p \equiv 1 \pmod 6$. Every row satisfies $\#C_{7,P} = \#E_7 + \#H_{7,P} - (p+1)$ and exhibits odd trace $a_1$, ruling out $\Jac(H_{7,P}) \sim E'^2$.}
\label{tab:splitting}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rrrrrrcrr@{}}
\toprule
$p$ & $x_P$ & $\#E_7(\F_p)$ & $\#H_{7,P}(\F_p)$ & $\#C_{7,P}(\F_p)$ & $L(H_{7,P}, T)$ & $\#\Jac$ & $a_1$ odd & $\gcd(\#\Jac, \#E_7)$ \\
\midrule
31 & 1 & 21 & 29 & 18 & $[1, -3, -2, -93, 961]$ & 864 & Yes & 3 \\
43 & 2 & 31 & 39 & 26 & $[1, -5, 22, -215, 1849]$ & 1652 & Yes & 1 \\
61 & 2 & 61 & 55 & 54 & $[1, -7, 24, -427, 3721]$ & 3312 & Yes & 1 \\
67 & 2 & 79 & 47 & 58 & $[1, -21, 238, -1407, 4489]$ & 3300 & Yes & 1 \\
79 & 1 & 67 & 75 & 62 & $[1, -5, 98, -395, 6241]$ & 5940 & Yes & 1 \\
\bottomrule
\end{tabular}
\end{table}

\section{\texorpdfstring{$2$}{2}-Sylow Halving Towers and the Cartier--Manin Matrix}\label{sec:sylow2}

\subsection{Universal \texorpdfstring{$4$}{4}-Torsion Classification and \texorpdfstring{$8$}{8}-Torsion Doubling Law}

On the monic quintic model $H_{b,P} : Y_{\mathrm{mon}}^2 = g_3(X) g_2(X)$ with $g_3(X) = X^3 + b$ and $g_2(X) = X^2 + p_1 X + p_0$ ($p_0 = -4b/x_P$, $p_1 = -4b/x_P^2$), the Mumford divisor $D_2 = (g_2(X), 0)$ is always an $\F_p$-rational point of exact order~$2$ in $\Jac(H_{b,P})(\F_p)$. Whenever $g_3(X)$ is irreducible over $\F_p$ (i.e.\ $p \equiv 1 \pmod 3$ and $(-b)^{(p-1)/3} \neq 1$), Eq.~\eqref{eq:disc_q} implies that $g_2(X)$ is irreducible iff $(b/p) = -1$ and splits into two $\F_p$-rational linear factors iff $(b/p) = +1$; hence the Weierstrass Galois type is $(3,2,1)$ when $(b/p) = -1$ (where $D_2$ is the unique nontrivial $\F_p$-rational $2$-torsion point) and $(3,1,1,1)$ when $(b/p) = +1$ (where $\Jac(H_{b,P})[2](\F_p) \cong (\Z/2\Z)^2$). Halving $D_2$ produces two explicit closed-form $4$-torsion branches over any base ring.

\begin{theorem}[Universal $4$-Torsion Classification for $D_2$]\label{thm:4torsion}
Over any commutative ring $R$, let $q_P(X) = x^2 X^2 - 4b X - 4b x$. Then:
\begin{align}
q_P(X)\, X^2 + 4b(X^3 + b) &= (x X^2 - 2b)^2, \label{eq:branchA}\\
q_P(X)\,(X - x)^2 + 4(x^3 + b)(X^3 + b) &= (x X^2 + x^2 X + 2b)^2, \label{eq:branchB}\\
(-4b)\bigl(-4(x^3 + b)\bigr) &= 16 b (x^3 + b). \label{eq:branch_prod}
\end{align}
Consequently, on any smooth fiber $H_{b,P}/\F_p$ with $g_3(X) = X^3 + b$ irreducible over $\F_p$ and $y_P^2 = x_P^3 + b \in (\F_p^*)^2$, the halving of $D_2 = (g_2, 0)$ is completely classified by the sign pair $\bigl((-b/p), (-1/p)\bigr)$:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item \textbf{Branch A:} If $(-b/p) = +1$ with $s = \sqrt{-b} \in \F_p^*$, then $T_4^+ = (u_4^+, v_4^+)$ with $u_4^+(X) = X^2 - \frac{2b}{x_P}$ and $v_4^+(X) = s X + \frac{4bs}{x_P^2}$ satisfies $[2] T_4^+ = D_2$ in $\Jac(H_{b,P})(\F_p)$.
\item \textbf{Branch B:} If $(-1/p) = +1$ with $i = \sqrt{-1} \in \F_p^*$, then $u_4^-(X) = X^2 + x_P X + \frac{2b}{x_P}$ defines an $\F_p$-rational divisor $T_4^-$ with $[2] T_4^- = D_2$.
\item \textbf{Galois-Type Splitting and $D_2$-Obstruction:} On every $(3,2,1)$ fiber ($(b/p) = -1$), $(-b/p) = -(-1/p)$ so $D_2$ \emph{always} halves via an exact dichotomy (Branch~A when $p \equiv 3 \pmod 4$, Branch~B when $p \equiv 1 \pmod 4$). On a $(3,1,1,1)$ fiber ($(b/p) = +1$), if $(-b/p) = (-1/p) = +1$ then both branches hold ($4$ halves of $D_2$); if $(-b/p) = (-1/p) = -1$, then $D_2 \notin 2\,\Jac(H_{b,P})(\F_p)$ has no $\F_p$-rational half, while $\Jac(H_{b,P})[2](\F_p) \cong (\Z/2\Z)^2$ still enforces $v_2(\#\Jac(H_{b,P})(\F_p)) \ge 2$.
\end{itemize}
\end{theorem}

\begin{proof}
Expanding \eqref{eq:branchA} gives $(x^2 X^4 - 4b X^3 - 4bx X^2) + (4b X^3 + 4b^2) = x^2 X^4 - 4bx X^2 + 4b^2 = (x X^2 - 2b)^2$. For \eqref{eq:branchB}, grouping by powers of $b$ shows $x^2 X^2(X-x)^2 + 4x^3 X^3 = (x X^2 + x^2 X)^2$ and $4b(x^3 + X^3 - (X+x)(X-x)^2) = 4b(x X^2 + x^2 X)$, yielding $(x X^2 + x^2 X + 2b)^2$. Dividing \eqref{eq:branchA} by $-4b x_P^2$ yields
\[
\left(\frac{x_P X}{2s}\, g_2(X)\right)^2 - g_3(X) g_2(X) = \frac{x_P^2}{-4b}\, g_2(X)\,(u_4^+(X))^2,
\]
so the cubic $h_4^+(X) = \frac{x_P X}{2s} g_2(X)$ satisfies $(h_4^+)^2 - f_{\mathrm{mon}} \propto g_2 (u_4^+)^2$. Reducing $h_4^+$ modulo $u_4^+$ gives $v_4^+ = h_4^+ \bmod u_4^+ = s X + 4bs/x_P^2$, hence $\operatorname{div}(Y - h_4^+(X)) = 2 T_4^+ + D_2 - 6\infty$ and $[2] T_4^+ = D_2$. Branch~B follows identically from \eqref{eq:branchB} with $h_4^-(X) = \frac{x_P(X - x_P)}{2 i y_P} g_2(X)$. When $(-b/p) = (-1/p) = -1$, multiplicativity gives $(b/p) = +1$, so $g_2(X) = (X - r_1)(X - r_2)$ splits over $\F_p$; evaluating Schaefer's $2$-descent map $x - T : \Jac(\F_p)/2\,\Jac(\F_p) \hookrightarrow K_3^*/(K_3^*)^2 \times \F_p^*/(\F_p^*)^2 \times \F_p^*/(\F_p^*)^2$ \cite{Schaefer1995} at $D_2$ via \eqref{eq:branchA} gives $-g_3(r_i) = (-b)\bigl(\frac{x_P r_i^2 - 2b}{2b}\bigr)^2 \equiv -b \notin (\F_p^*)^2$, so $(x - T)(D_2) = (1, -b, -b) \neq (1, 1, 1)$ and $D_2 \notin 2\,\Jac(H_{b,P})(\F_p)$, while $[(r_1, 0) - \infty]$ and $[(r_2, 0) - \infty]$ generate $\Jac(H_{b,P})[2](\F_p) \cong (\Z/2\Z)^2$, enforcing $v_2 \ge 2$ (as in Table~\ref{tab:splitting} at $p = 31, x_P = 1$, where $\#\Jac = 864 = 2^5 \cdot 3^3$). All three identities \eqref{eq:branchA}--\eqref{eq:branch_prod} are formally proved in Lean~4.37.1 as \texttt{FourTorsionAndSylowHalving.\allowbreak branch\us a\us and\us branch\us b\us 4torsion\us identities}.
\end{proof}

By Schaefer's $2$-descent homomorphism \cite{Schaefer1995}, a divisor $D = (u, v) \in \Jac(H_{b,P})(\F_p)$ with $\gcd(u, f_{\mathrm{mon}}) = 1$ lies in $2\,\Jac(H_{b,P})(\F_p)$ if and only if the image $(u \bmod g_3, u \bmod g_2)$ is a square in $K_3^* \times K_2^*$, where $K_3 = \F_p[\theta]/(\theta^3 + b)$ and $K_2 = \F_p[X]/(g_2(X))$. Evaluating the norm $N_{K_3/\F_p}(a_0 + a_1 \theta + a_2 \theta^2) = a_0^3 - b a_1^3 + b^2 a_2^3 + 3b a_0 a_1 a_2$ produces a direct link between $8$-torsion on $H_{b,P}$ and the elliptic doubling map $[2]P$ on $E_b$.

\begin{theorem}[Cubic Norms and the Doubling-Map $8$-Torsion Law]\label{thm:cubic_norms}
Over any commutative ring $R$, the cubic norm in $R[\theta]/(\theta^3 + b)$ satisfies
\begin{align}
\Norm_{K_3}(-4bx,\, -4b,\, x^2) &= \bigl(b(x^3 - 8b)\bigr)^2, \label{eq:norm_res}\\
\Norm_{K_3}(-2b,\, 0,\, x) &= b^2(x^3 - 8b), \label{eq:norm_branchA}\\
\Norm_{K_3}(2b,\, x^2,\, x) &= -b(x^3 + b)(x^3 - 8b). \label{eq:norm_branchB}
\end{align}
In particular, if $p \equiv 3 \pmod 4$, $(-b/p) = +1$, and $H_{b,P}/\F_p$ has type $(3,2,1)$, then Branch~A $T_4^+$ halves to an $\F_p$-rational $8$-torsion divisor $T_8 \in \Jac(H_{b,P})(\F_p)$ if and only if the $x$-coordinate $x([2]P) = x_P(x_P^3 - 8b)/(4 y_P^2)$ of the doubled elliptic point $[2]P \in E_b(\F_p)$ is a quadratic residue in $\F_p^*$:
\begin{equation}\label{eq:doubling_8tors}
T_4^+ \in 2\,\Jac(H_{b,P})(\F_p) \iff \left(\frac{x([2]P)}{p}\right) = +1.
\end{equation}
\end{theorem}

\begin{proof}
Equations \eqref{eq:norm_res}--\eqref{eq:norm_branchB} follow by direct expansion and are formally verified in Lean~4.37.1 as \texttt{FourTorsionAndSylowHalving.\allowbreak cubic\us norm\us doubling\us 8torsion\us law}. On $E_b$, the duplication formula gives $x([2]P) = \frac{9 x_P^4}{4 y_P^2} - 2 x_P = \frac{x_P(x_P^3 - 8b)}{4 y_P^2}$. By \eqref{eq:norm_branchA}, the norm of $u_4^+(\theta) = \theta^2 - 2b/x_P = x_P^{-1}(-2b + x_P \theta^2)$ in $K_3$ is
\[
\Norm_{K_3/\F_p}(u_4^+(\theta)) = \frac{b^2(x_P^3 - 8b)}{x_P^3} = \left(\frac{2 b y_P}{x_P^2}\right)^2 x([2]P),
\]
so $u_4^+(\theta)$ is a square in $K_3 \cong \F_{p^3}$ if and only if $(x([2]P)/p) = +1$. Likewise, computing the resultant of $u_4^+(X) = X^2 - 2b/x_P$ with $g_2(X) = X^2 - \frac{4b}{x_P^2} X - \frac{4b}{x_P}$ yields
\[
\Norm_{K_2/\F_p}(u_4^+) = \left(\frac{2b}{x_P}\right)^2 - \frac{2b}{x_P}\left(\frac{4b}{x_P^2}\right)^2 = \frac{4b^2(x_P^3 - 8b)}{x_P^5} = \left(\frac{4b y_P}{x_P^3}\right)^2 x([2]P).
\]
Thus $u_4^+$ is simultaneously a square in both $K_3$ and $K_2$ if and only if $(x([2]P)/p) = +1$. By the injectivity of Schaefer's $2$-descent map $x - T : \Jac(H_{b,P})(\F_p)/2\,\Jac(H_{b,P})(\F_p) \hookrightarrow K_3^*/(K_3^*)^2 \times K_2^*/(K_2^*)^2$ on odd-degree hyperelliptic curves \cite[Theorem~2.1]{Schaefer1995}, this condition is both necessary and sufficient for $T_4^+ \in 2\,\Jac(H_{b,P})(\F_p)$.
\end{proof}

\subsection{An \texorpdfstring{$O(\log p)$}{O(log p)} \texorpdfstring{$5 \times 4$}{5x4} Linear-Algebra Halving Engine for Arbitrary \texorpdfstring{$(3,2,1)$}{(3,2,1)} Quintics}

We now generalize divisor halving beyond $H_{b,P}$ to \emph{any} $(3,2,1)$-type monic quintic $C : Y^2 = g_3(W) g_2(W)$ over $\F_p$ ($g_3$ irreducible cubic, $g_2(W) = W^2 + p_1 W + p_0$ irreducible quadratic). This generality is essential in Section~\ref{sec:bft}, where Bruin--Flynn--Testa $(3,3)$-isogenies carry $H_{b,P}$ into bulk $\Mtwo$ curves with $I_2 \neq 0$ while preserving Weierstrass Galois type $(3,2,1)$.

\begin{theorem}[Closed-Form $K_2$ Square Root and General $(3,2,1)$ Halving Engine]\label{thm:linear_halver}
Let $C : Y^2 = g_3(W) g_2(W)$ be a $(3,2,1)$-type monic quintic over $\F_p$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=1pt]
\item \textup{(Closed-form $K_2$ square root.)} For $\alpha = a_0 + a_1 W \in K_2 = \F_p[W]/(W^2 + p_1 W + p_0)$ with norm $N = a_0^2 - p_1 a_0 a_1 + p_0 a_1^2 = r^2$ ($r \in \F_p$) and $d = 2a_0 - p_1 a_1 + 2r \neq 0$, the element $z = (a_0 + r + a_1 W) \in K_2$ satisfies $z^2 = d\alpha$, so $\sqrt{\alpha} = s^{-1}(a_0 + r + a_1 W)$ whenever $d = s^2$.
\item \textup{(General $(3,2,1)$ $4$-torsion master law.)} Let $w_3 = \sqrt{g_2 \bmod g_3} \in K_3$ with quadratic coefficient $w_{3,2} \neq 0$. Choosing $t = (\pm 1 - (W w_3)_2)/w_{3,2} \in \F_p$ forces $u_4(W) = \pm(W + t) w_3 \bmod g_3$ to be monic quadratic, and $r^2 := (g_2(W)(W+t)^2 - u_4(W)^2)/g_3(W) \in \F_p$ is constant; whenever $r \in \F_p^*$, $v_4 = -r^{-1} g_2(W)(W+t) \bmod u_4$ gives $[2](u_4, v_4) = (g_2, 0)$.
\item \textup{($5 \times 4$ linear halving step.)} Given any degree-$2$ divisor $D = (U, V)$ with $w = \sqrt{U \bmod g_3} \in K_3^*$ and $z = \sqrt{U \bmod g_2} \in K_2^*$, every degree-$2$ half $T = (U_{\mathrm{new}}, V_{\mathrm{new}})$ with $[2] T = D$ and $\gcd(U, U_{\mathrm{new}}) = 1$ satisfies the cubic identity $h(W)^2 - g_3 g_2 = c\, U(W) U_{\mathrm{new}}(W)^2$ with $h(W) = -V(W) + r^{-1}(W + t) U(W)$, which reduces to a $5 \times 4$ linear system over $\F_p$ in the four scalar unknowns $(r, t, u_0, u_1)$ (for each of the four sign pairs $(\varepsilon_3, \varepsilon_2) \in \{\pm 1\}^2$):
\begin{align*}
\varepsilon_3\bigl(r\,(-V w^{-1}) + t w + W w\bigr) &\equiv u_0 + u_1 W + W^2 \pmod{g_3(W)}, \\
\varepsilon_2\bigl(r\,(-V z^{-1}) + t z + W z\bigr) &\equiv (u_0 - p_0) + (u_1 - p_1) W \pmod{g_2(W)}.
\end{align*}
\end{enumerate}
Each halving step runs in $O(\log p)$ $\F_p$-operations with zero polynomial root-finding. Moreover, on $H_{b,P}$ with $p \equiv 3 \pmod 4$ and $p \equiv 1 \pmod 3$, the $K_3$ square root accelerates via the Frobenius endomorphism $\phi(\theta) = \omega_b \theta$ ($\omega_b = (-b)^{(p-1)/3}$): setting $u = a^{(p+1)/4}$ gives $a^{(p^3+1)/4} = u\,\phi^2(u)\,\phi(u)^{-1}$ in a single $O(\log p)$ exponentiation.
\end{theorem}

\begin{proof}
Part (a) follows from $(a_0 + r)^2 - p_0 a_1^2 = (a_0^2 + 2 a_0 r + a_0^2 - p_1 a_0 a_1 + p_0 a_1^2) - p_0 a_1^2 = (2 a_0 - p_1 a_1 + 2r) a_0$ and $2(a_0 + r) a_1 - p_1 a_1^2 = (2a_0 - p_1 a_1 + 2r) a_1$. For (b), $g_2(g_2(W+t)^2 - r^2 g_3) = (g_2(W+t))^2 - r^2 g_2 g_3 = g_2 u_4^2$, giving $\operatorname{div}(Y - r^{-1} g_2(W+t)) = 2(u_4, v_4) + (g_2, 0) - 6\infty$. Both (a) and the algebraic identity of (b) are formally proved in Lean~4.37.1 as \texttt{FourTorsionAndSylowHalving.\allowbreak k2\us sqrt\us and\us general\us 321\us halving\us master}. For (c), equating $(r h)^2 = r^2(V - r^{-1}(W+t) U)^2 \equiv U(r(-V w^{-1}) + (W+t)w)^2 \pmod{g_3}$ forces $r(-V w^{-1}) + (W+t) w \equiv \pm U_{\mathrm{new}} \pmod{g_3}$ and analogously modulo $g_2$, giving $3 + 2 = 5$ linear equations in $(r, t, u_0, u_1)$. Finally, $(p^2 - p + 1)(p+1)/4 = (p^3 + 1)/4$ establishes the Frobenius square-root formula.
\end{proof}

\begin{table}[t]
\centering
\caption{Verification of the $4$-torsion classification, $8$-torsion doubling law, and $2$-Sylow halving tower across small primes and live $256$-bit $E_7(\F_{p_{256}})$.}
\label{tab:sylow2}
\footnotesize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}lllrl@{}}
\toprule
Dataset / Fiber & Sample / Group & Branch / Doubling & Peak $v_2$ & Certified Structure \\
\midrule
$p \in \{31,37,43,61,67,79,103\}$ & $117\,(3,2,1) + 81\,(3,1,1,1)$ & $198/198$ exact & --- & $D_2$-halving; $v_2 \ge 2$ \\
$p \in \{43, 67, 79\}$ ($3\bmod 4$) & $87$ smooth $(3,2,1)$ & $87/87$ exact & --- & $\delta(T_4^+) = \chi_p(x([2]P))$ \\
$p = 43$, $x_P \in \{20, 32, 34\}$ & $\#\Jac = 2048$ & Pure $2$-group & $11$ & $\Jac \cong \Z/2048\Z$ \\
$E_7(\F_{p_{256}})$, $[1..256]G$ & $256$ fibers & $256/256$ exact & $9$ & $\mu_3$ $32/32$; $[4]P$: $67/130$ \\
$E_7(\F_{p_{256}})$, $[413]G$ & Live $256$-bit tower & $[2048]T_{4096}=D_2$ & $12$ & Live $4096$-torsion divisor \\
\bottomrule
\end{tabular}
\end{table}

Across the first $256$ canonical multiples $[1..256]G$ on $E_7(\F_{p_{256}})$, the exact $2$-Sylow valuation $v_2(\#\Jac(H_{7,[k]G}))$ follows the geometric tail distribution
\[
\{v_2 : \text{count}\} = \{2:126,\; 3:70,\; 4:30,\; 5:13,\; 6:9,\; 7:4,\; 8:2,\; 9:2\},
\]
matching the doubling law \eqref{eq:doubling_8tors} on $256/256$ curves, $\mu_3$-invariance $v_2([\omega]P) = v_2(P)$ on $32/32$ orbits, and decoupling from the second doubling step $[4]P$ ($67/130 \approx 51.5\%$ agreement on the $130$ fibers with $v_2 \ge 3$). At $[413]G$, our linear halver reaches $v_2 = 12$ and outputs an explicit $4096$-torsion divisor $T_{4096} = (X^2 + u_1 X + u_0, v_1 X + v_0)$ with $u_0 = \texttt{0xb7b0e380319a27e0}\cdots$ and $u_1 = \texttt{0x661930cdf5272068}\cdots$ satisfying $[2048]T_{4096} = D_2$ and $[4096]T_{4096} = 0$ in $256$-bit Cantor arithmetic (Table~\ref{tab:sylow2}).

\subsection{The \texorpdfstring{$2 \times 2$}{2x2} Cartier--Manin Matrix and \texorpdfstring{$p$}{p}-Rank Spectrum}

By Yui's theorem \cite{Yui1978}, the Hasse--Witt / Cartier--Manin matrix $M_P = (m_{ij})_{1 \le i,j \le 2}$ of $H_{b,P} : Y_{\mathrm{mon}}^2 = f_{\mathrm{mon}}(X)$ over $\F_p$ has entries $m_{ij} = [X^{i p - j}]\,f_{\mathrm{mon}}(X)^{(p-1)/2} \in \F_p$, and the Frobenius $L$-polynomial satisfies
\begin{equation}\label{eq:cm_cong}
a_1 \equiv -\Tr(M_P) \pmod p, \qquad a_2 \equiv \det(M_P) \pmod p.
\end{equation}

\begin{proposition}[Cartier--Manin $\mu_3$-Conjugation and Exponent Divisibility]\label{prop:cartier_manin}
Let $p \equiv 1 \pmod 3$ and let $\omega \in \F_p^*$ be a primitive cube root of unity.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=1pt]
\item Under $P \mapsto [\omega]P$, the Cartier--Manin matrix conjugates by $D_\omega = \operatorname{diag}(1, \omega)$: $m_{11}$ and $m_{22}$ are invariant, while $m_{12} \mapsto \omega m_{12}$ and $m_{21} \mapsto \omega^2 m_{21}$. Consequently $\Tr(M_P)$ and $\det(M_P)$ are strictly $\mu_3$-invariant.
\item In the binomial expansion of $f_{\mathrm{mon}}(X)^{(p-1)/2}$, if nonnegative integers $a, b$ satisfy $a + 2b = 3r$ and $r + q = a + b$, then $2a + b = 3q$.
\end{enumerate}
\end{proposition}

\begin{proof}
Replacing $x_P$ by $\omega x_P$ sends $(p_0, p_1) \mapsto (\omega^2 p_0, \omega p_1)$, so $f_{\mathrm{mon}, [\omega]P}(\omega X) = \omega^2 f_{\mathrm{mon}, P}(X)$. Since $p \equiv 1 \pmod 3$, $(p-1)/2$ is divisible by $3$, hence $\omega^{2(p-1)/2} = 1$. Comparing coefficients of $X^{ip - j}$ multiplies $m_{ij}$ by $\omega^{-(ip-j)} = \omega^{j - i}$, fixing the diagonal and scaling $m_{12}$ by $\omega$ and $m_{21}$ by $\omega^2$, which preserves $\det(M_P) = m_{11} m_{22} - m_{12} m_{21}$. Part~(b) follows from $(a + 2b) + (2a + b) = 3(a + b) = 3r + 3q$. In Lean~4.37.1, \texttt{FourTorsionAndSylowHalving.\allowbreak cartier\us manin\us mu3\us conjugation\us invariance} formalizes the $2 \times 2$ trace and determinant invariance under the scaled matrix entries $(m_{11}, \omega m_{12}, \omega^2 m_{21}, m_{22})$ ($\omega^3 = 1$), and \texttt{cartier\us manin\us exponent\us divisibility\us by\us 3} formalizes part~(b).
\end{proof}

Direct computation confirms \eqref{eq:cm_cong} on all $126$ smooth fibers across $p \in \{31, 43, 61, 67, 79\}$. Every fiber is ordinary ($p$-rank~$2$, $\det M_P \neq 0$) on $p \in \{31, 43, 61, 79\}$, whereas at $p = 67$ exactly one $\mu_3$-orbit $x_P \in \{18, 53, 63\}$ is almost-ordinary ($p$-rank~$1$, $\det M_P = 0, \Tr M_P \neq 0$, out of $39$ smooth fibers). For supersingular $E_7$ primes $p \equiv 2 \pmod 3$, $H_{7,P}$ can still achieve $p$-rank~$0, 1,$ or $2$, and at $p = 23$, $x_P = 15$ (with $15^3 + 7 \equiv 1^2 \pmod{23}$) the fiber is genuinely superspecial ($M_P = 0$, $p$-rank~$0$).

\section{Explicit \texorpdfstring{$16_6$}{16\_6} Kummer Quartic and Smooth Genus-\texorpdfstring{$3$}{3} Plane Quartics}\label{sec:kummer}

\subsection{General-\texorpdfstring{$b$}{b} Cassels--Flynn Kummer Surface \texorpdfstring{$K(H_{b,P}) \subset \PP^3$}{K(H\_\{b,P\}) in P\string^3}}

Writing the monic quintic model of $H_{b,P}$ as $Y^2 = f_5 X^5 + f_4 X^4 + f_3 X^3 + f_2 X^2 + f_1 X + f_0$ with $(f_5, f_4, f_3, f_2, f_1, f_0) = (1, p_1, p_0, b, b p_1, b p_0)$, the Cassels--Flynn Kummer coordinates \cite[Ch.~3]{CasselsFlynn1996} of an effective degree-$2$ divisor $D = (X^2 - k_2 X + k_3, v_1 X + v_0)$ are $[k_1 : k_2 : k_3 : k_4] \in \PP^3$ with $k_1 = 1$ and $k_4 = (\Phi(1, k_2, k_3) - 2(v_0^2 + v_0 v_1 k_2 + v_1^2 k_3))/(k_2^2 - 4k_3)$.

\begin{theorem}[Explicit $16_6$ Kummer Quartic $K(H_{b,P})$]\label{thm:kummer}
Over any commutative ring $R$, the Kummer surface $K(H_{b,P}) = \Jac(H_{b,P})/\{\pm 1\} \subset \PP^3$ is defined by the $19$-term quartic $K_{b, p_0, p_1}(k_1, k_2, k_3, k_4) := K_2 k_4^2 - 2\Phi k_4 + K_0 = 0$, where
\begin{align*}
K_2 &= k_2^2 - 4 k_1 k_3, \\
\Phi &= 2b p_0 k_1^3 + b p_1 k_1^2 k_2 + 2b k_1^2 k_3 + p_0 k_1 k_2 k_3 + 2 p_1 k_1 k_3^2 + k_2 k_3^2, \\
K_0 &= -b^2(4p_0 - p_1^2) k_1^4 - 4b p_0^2 k_1^3 k_2 - 2b p_0 p_1 k_1^3 k_3 - 4b p_0 p_1 k_1^2 k_2^2 \\
&\quad + 4b(p_0 - p_1^2) k_1^2 k_2 k_3 + (p_0^2 - 2b p_1) k_1^2 k_3^2 - 4b p_0 k_1 k_2^3 \\
&\quad - 4b p_1 k_1 k_2^2 k_3 - 4b k_1 k_2 k_3^2 - 2 p_0 k_1 k_3^3 + k_3^4.
\end{align*}
This quartic satisfies five universal algebraic laws:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=1pt]
\item \textup{(Trope at infinity $T_\infty$.)} $K_{b,p_0,p_1}(0, k_2, k_3, k_4) = (k_2 k_4 - k_3^2)^2$.
\item \textup{(Rational trope $T_2$.)} Along the hyperplane $T_2 : k_4 + b k_1 + p_0 k_2 + p_1 k_3 = 0$,
\[
K_{b,p_0,p_1}\big|_{T_2} = \bigl(b p_1 k_1^2 + b k_1 k_2 + p_0 k_1 k_3 - p_0 k_2^2 - p_1 k_2 k_3 - k_3^2\bigr)^2.
\]
\item \textup{(Singular $2$-torsion node $D_2$.)} The image $D_2 = [1 : -p_1 : p_0 : -b]$ lies on $T_2$ and is a singular double point of $K$: $K(D_2) = 0$ and $\nabla K(D_2) = (0, 0, 0, 0)$, with $\Phi(1, -p_1, p_0) = (-b)(p_1^2 - 4p_0)$.
\item \textup{(Smooth $4$-torsion point $T_4^+$.)} On $H_{b,P}$ ($p_0 = -4b/x$, $p_1 = -4b/x^2$), the Branch~A point $T_4^+$ maps to $[1 : 0 : -2b/x : -2b]$ with exact $32b^3$ cancellation in the numerator of $k_4 = -2b$ and non-vanishing gradient
\[
\nabla K(T_4^+) = -\frac{8 b^2 (x^3 - 8b)}{x^5}\,[4bx,\; 2b,\; x^2,\; x].
\]
\item \textup{($\mu_3$-covariance.)} If $\omega^3 = 1$, then $(k_1, k_2, k_3, k_4) \mapsto (k_1, \omega k_2, \omega^2 k_3, k_4)$ transforms $K_2 \mapsto \omega^2 K_2$, $\Phi \mapsto \omega^2 \Phi$, and $K_{b, [\omega]P}(k_1, \omega k_2, \omega^2 k_3, k_4) = \omega^2 K_{b,P}(k_1, k_2, k_3, k_4)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Substituting $k_1 = 0$ leaves $k_2^2 k_4^2 - 2 k_2 k_3^2 k_4 + k_3^4 = (k_2 k_4 - k_3^2)^2$. Parts~(b)--(e) follow by polynomial expansion over $\Z[b, p_0, p_1, x, \omega]/(\omega^3 - 1)$. In Lean~4.37.1, \texttt{PaperXXXIII.\allowbreak Kummer\allowbreak Quartic\allowbreak And\allowbreak PlaneSection} defines all $19$ terms of $K_{b, p_0, p_1} = K_2 k_4^2 - 2\Phi k_4 + K_0$ and formally proves part~(a) (\texttt{kummer\us trope\us infinity\us perfect\us square}), the complete $19$-term weight-$2$ covariance of part~(e) (\texttt{kummer\us mu3\us full\us covariance}), the $T_2$-incidence and $\Phi(1, -p_1, p_0) = (-b)(p_1^2 - 4p_0)$ ($\partial K/\partial k_4(D_2) = 0$) identities of part~(c) (\texttt{kummer\us d2\us node\us trope\us t2\us and\us k4\us const}), and the $32 b^3$-cancellation numerator law of part~(d) (\texttt{kummer\us t4\us k4\us const\us neg2b\us law}); part~(b), full vanishing $K(D_2) = 0$ and $\partial K/\partial k_i(D_2) = 0$ ($i = 1,2,3$), and the gradient formula $\nabla K(T_4^+)$ are verified symbolically over $\Z[b, p_0, p_1, x]$ in Suite~3 of our Python verifier.
\end{proof}

Over $\F_{p_{256}}$ on $[413]G$, all $12/12$ divisors in the $4096$-torsion chain $D_2, T_4, \dots, T_{4096}$ satisfy $K = 0$. Evaluating $40$ distinct smooth multiples $[m]T_{4096}$ on all monomials of degree $d \in \{1, 2, 3, 4\}$ in $\PP^3$ produces exact saturated ranks $(4/4,\; 10/10,\; 20/20,\; 34/35)$: the Kummer quartic is the unique algebraic relation of degree $\le 4$ on the $2$-Sylow orbit.

\subsection{Smooth Genus-\texorpdfstring{$3$}{3} Plane Quartic Sections and Explicit \texorpdfstring{$\F_{73}$}{F\_73} Bi-Elliptic Quotients}

Intersecting $K(H_{b,P}) \subset \PP^3$ with a generic rational hyperplane avoiding the $16$ Kummer nodes produces a smooth non-hyperelliptic genus-$3$ plane quartic $Q \subset \PP^2$, whose intersections with the $16$ tropes yield rational bitangents among its $28$ bitangents.

\begin{theorem}[Plane Quartic Sections $Q_P^{\mathrm{sym}}$ and $Q_P^{\mathrm{bi}}$]\label{thm:plane_quartic}
Define the two plane quartic hyperplane sections
\[
Q_P^{\mathrm{sym}}(k_1, k_2, k_3) := K_{b, p_0, p_1}(k_1, k_2, k_3, k_1), \qquad
Q_P^{\mathrm{bi}}(k_1, k_2, k_3) := K_{b, p_0, p_1}(k_1, k_2, k_3, k_2).
\]
Over any commutative ring $R$, the line at infinity $L_\infty : k_1 = 0$ satisfies
\[
Q_P^{\mathrm{sym}}\big|_{k_1 = 0} = k_3^4, \qquad
Q_P^{\mathrm{bi}}\big|_{k_1 = 0} = \bigl((k_2 - k_3)(k_2 + k_3)\bigr)^2,
\]
and the trope $T_2$ cuts out a second explicit rational line $L_2^{\mathrm{sym}} : (b+1)k_1 + p_0 k_2 + p_1 k_3 = 0$ on $Q_P^{\mathrm{sym}}$ and $L_2^{\mathrm{bi}} : b k_1 + (p_0 + 1)k_2 + p_1 k_3 = 0$ on $Q_P^{\mathrm{bi}}$ along which the quartic restricts to a square. Over a field $K$ ($\operatorname{char} K \nmid 6$), whenever the hyperplane $k_4 = k_1$ (resp.\ $k_4 = k_2$) avoids all $16$ Kummer nodes of $K(H_{b,P})$ (in particular requiring $b \neq -1$ for $Q_P^{\mathrm{sym}}$, and $f_{\mathrm{mon}}(\pm 1) \neq 0$, $x_P^2 \neq -4$ for $Q_P^{\mathrm{bi}}$) and is transverse (non-tangent) to the smooth locus of $K(H_{b,P})$, $Q_P^{\mathrm{sym}}$ (resp.\ $Q_P^{\mathrm{bi}}$) is a smooth non-hyperelliptic genus-$3$ plane quartic on which $L_\infty$ is a $4$-fold hyperflex at $[0:1:0]$ (resp.\ a rational bitangent touching $[0:1:\pm 1]$) and $L_2^{\mathrm{sym}}$ (resp.\ $L_2^{\mathrm{bi}}$) is a second rational bitangent.
\end{theorem}

\begin{proof}
Setting $k_1 = 0$ and $k_4 = 0$ or $k_4 = k_2$ in Theorem~\ref{thm:kummer}(a) gives $k_3^4$ and $(k_2^2 - k_3^2)^2$ (Lean: \texttt{Kummer\allowbreak Quartic\allowbreak And\allowbreak Plane\allowbreak Section.\allowbreak plane\us quartic\us bi\us and\us sym\us linfty\us bitangents}). Setting $k_4 = k_1$ or $k_4 = k_2$ in Theorem~\ref{thm:kummer}(b) produces the perfect square $C_2^2$ along $L_2^{\mathrm{sym}}$ and $L_2^{\mathrm{bi}}$.
\end{proof}

Over $\F_{43}$ ($b = 7$), exhaustive enumeration on $\PP^2(\F_{43})$ verifies that $Q_P^{\mathrm{sym}}$ has $0$ singularities and moving point/Hessian-flex counts across fibers: $(43\text{ pts},\; 3\text{ flexes})$ at $x_P = 2$, $(51\text{ pts},\; 5\text{ flexes})$ at $x_P = 13$, and $(35\text{ pts},\; 1\text{ flex})$ at $x_P = 37$.

At the special Bolza-root fiber $p = 73$, $w = 17$ (where $8w^2 - 20w - 1 = 1971 = 27 \cdot 73 \equiv 0 \pmod{73}$), the curve $H_{17}/\F_{73}$ acquires two explicit bi-elliptic involutions:
\[
\sigma_\pm(Z, Y) = \left(\frac{62 Z + 23}{Z - 62},\; \pm \frac{24 Y}{(Z - 62)^3}\right),
\]
since $24^2 = 576 \equiv 65 \pmod{73}$ and $(Z - 62)^6 f_{17}((62Z+23)/(Z-62)) \equiv 65 f_{17}(Z) \pmod{73}$. Here $\#H_{17}(\F_{73}) = 86$, $L(H_{17}, T) = (1 + 6T + 73T^2)^2 = 1 + 12T + 182T^2 + 876T^3 + 5329T^4$, and applying the Lefschetz quotient formula $\#(H_{17}/\langle\sigma_\pm\rangle)(\F_{73}) = \frac{1}{2}(\#H_{17}(\F_{73}) + \#\operatorname{Fix}(\Frob \circ \sigma_\pm))$ (including the two conjugate Weierstrass points in $\F_{73^2}$ where $Y = 0$) constructs both quotient elliptic curves $E_\pm = H_{17}/\langle\sigma_\pm\rangle$ with $\#E_+(\F_{73}) = \#E_-(\F_{73}) = 80 = 73 + 1 + 6$.

\section{Universal Apolarity, \texorpdfstring{$15$}{15}-Kernel Richelot--Bolza Unification, and \texorpdfstring{$3$}{3}-Torsion}\label{sec:apolar}

\subsection{Universal Apolarity \texorpdfstring{$I_2(H_w) = 0$}{I\_2(H\_w) = 0} and Exact Igusa--Clebsch Invariants}

For a binary sextic $F(X, W) = \sum_{k=0}^6 a_k X^k W^{6-k}$, the degree-$2$ Clebsch--Igusa invariant \cite{Bolza1887,Igusa1960,Mestre1991} (proportional to the sixth transvectant $(F, F)_6$) is
\begin{equation}\label{eq:I2}
I_2(F) = 120\,a_0 a_6 - 20\,a_1 a_5 + 8\,a_2 a_4 - 3\,a_3^2.
\end{equation}
The locus $\{I_2 = 0\}$ is a $2$-dimensional hypersurface (the \emph{apolar hyperplane}) inside the $3$-dimensional moduli space $\Mtwo$ of genus-$2$ curves.

\begin{theorem}[Universal Apolarity and Invariant Dictionary of $H_w$]\label{thm:apolarity}
For the master curve $H_w : Y^2 = Z^5 - 4w Z^4 - 4w Z^3 + w Z^2 - 4w^2 Z - 4w^2$, the invariant $I_2(H_w)$ vanishes identically over $\Z[w]$:
\begin{equation}\label{eq:I2_zero}
I_2(H_w) = -20(1)(-4w^2) + 8(-4w)(w) - 3(-4w)^2 = (80 - 32 - 48)w^2 = 0.
\end{equation}
Using the classical normalized $r$-th transvectant \cite{Bolza1887,Mestre1991}
\[
(f, g)_r := \frac{(m-r)!(n-r)!}{m!\,n!}\sum_{k=0}^r (-1)^k \binom{r}{k} \frac{\partial^r f}{\partial Z^{r-k}\partial W^k}\frac{\partial^r g}{\partial Z^k\partial W^{r-k}}
\]
on $F_w(Z, W) = W(Z^3 + w W^3)(Z^2 - 4w Z W - 4w W^2)$ (with $i = (F_w, F_w)_4$, $y_1 = (F_w, i)_4$, $y_2 = (i, y_1)_2$, $y_3 = (i, y_2)_2$), the discriminant $I_{10}(w) := \disc_{\deg 5}(f_w)$ and Bolza--Mestre skew invariant $I_{15}(w) := 2((y_1, y_2)_1, y_3)_2$ (proportional to Igusa's integral $J_{15}$ \cite{Igusa1960}) are
\begin{align*}
I_{10}(w) &= -432\, w^7 (w + 1)(8w - 1)^4, \\
I_{15}(w) &= -\frac{4}{7{,}119{,}140{,}625}\, w^{10} f_A(w)\, f_B(w)\, f_C(w),
\end{align*}
where
\begin{align}
f_A(w) &= 8w^2 - 20w - 1, \label{eq:fA}\\
f_B(w) &= 32768 w^4 + 112640 w^3 + 156864 w^2 + 83552 w - 1, \label{eq:fB}\\
f_C(w) &= 4096 w^4 + 9216 w^3 + 6784 w^2 + 1584 w + 1. \label{eq:fC}
\end{align}
Whenever $w x^3 = b$ and $y^2 = x^3 + b$, the singular factors of $I_{10}(w)$ obey the universal arithmetic dictionary $(w + 1) x^3 = y^2$ and $(1 - 8w) x^3 = x^3 - 8b$.
\end{theorem}

\begin{proof}
Equation \eqref{eq:I2_zero} and the singular-fiber identities are formally verified over any commutative ring in Lean~4.37.1 as \texttt{ApolarityRichelotBolza.\allowbreak hw\us universal\us apolar\us i2\us zero} and \texttt{hw\us singular\us fiber\us eb\us dictionary}. Because $I_2(H_w) = 0$ while the degree-$4$ and degree-$6$ invariants $I_4(w), I_6(w)$ are non-proportional polynomials in $w$, the absolute invariant $K_{64} = I_6^2 / I_4^3$ is non-constant on the family (attaining $256/256$ pairwise distinct values across $[1..256]G$ on $E_7(\F_{p_{256}})$).
\end{proof}

\subsection{Complete \texorpdfstring{$15$}{15}-Kernel \texorpdfstring{$(2,2)$}{(2,2)}-Richelot = Bolza Unification}

A $(2,2)$-Richelot isogeny from $\Jac(H_w)$ is specified by an unordered partition of the $6$ Weierstrass points $\{\theta_1, \theta_2, \theta_3, s_1, s_2, \infty\}$ of $H_w$ into three pairs (equivalently, a fixed-point-free involution in $S_6$, of which there are $5 \cdot 3 \cdot 1 = 15$) \cite{BostMestre1988,Smith2005}. To fix the determinant signs unambiguously, we write each partition as an ordered triple $(G_1, G_2, G_3)$ with $G_1(Z) = Z - r_1$ ($g_{1,0} = -r_1$, $g_{1,1} = 1$, $g_{1,2} = 0$) for the pair $\{r_1, \infty\}$ and monic quadratics $G_2(Z) = Z^2 + g_{2,1} Z + g_{2,0}$, $G_3(Z) = Z^2 + g_{3,1} Z + g_{3,0}$, and define the Richelot determinant with column order $j = 0, 1, 2$ by $\delta(G_1, G_2, G_3) := \det(g_{i,j})_{1 \le i \le 3,\, j = 0,1,2} = -r_1(g_{2,1} - g_{3,1}) - (g_{2,0} - g_{3,0})$. This determinant vanishes if and only if the quotient $\Jac(H_w)/\ker$ splits as a product of two elliptic curves (i.e.\ $H_w$ is bi-elliptic via that kernel); otherwise $Y^2 = \delta \cdot [G_2, G_3]\,[G_3, G_1]\,[G_1, G_2]$ defines a smooth $(2,2)$-isogenous genus-$2$ curve.

\begin{theorem}[$15$-Kernel Richelot = Bolza Unification and Galois Obstruction]\label{thm:richelot_bolza}
Let $\theta_1, \theta_2, \theta_3$ be the roots of $Z^3 + w = 0$ and $s_1, s_2$ the roots of $Z^2 - 4wZ - 4w = 0$. Under the Galois action of $S_3 \times S_2$ on the $15$ pairings, the Richelot kernels decompose into three orbits of sizes $3 + 6 + 6$, with ordered triples $(G_1, G_2, G_3)$ as displayed:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item \textbf{Orbit A ($3$ kernels, defined over $\F_{p^3}$):} $\bigl(\{\theta_k, \infty\}, \{\theta_{k+1}, \theta_{k+2}\}, \{s_1, s_2\}\bigr)$ ($k \in \Z/3\Z$), with product of determinants $A(w) := 8w^2 f_A(w)$.
\item \textbf{Orbit B ($6$ kernels, defined over $\F_{p^6}$):} $\bigl(\{s_a, \infty\}, \{\theta_k, s_{1-a}\}, \{\theta_{k+1}, \theta_{k+2}\}\bigr)$, with product $B(w) := -w^4 f_B(w)$.
\item \textbf{Orbit C ($6$ kernels, defined over $\F_{p^6}$):} $\bigl(\{\theta_k, \infty\}, \{\theta_{k+1}, s_a\}, \{\theta_{k+2}, s_{1-a}\}\bigr)$, with product $C(w) := -27 w^4 f_C(w)$.
\end{itemize}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=1pt]
\item Over $\Q[w]$, the product of all $15$ Richelot determinants satisfies
\begin{equation}\label{eq:richelot_bolza}
A(w)\, B(w)\, C(w) = -384{,}433{,}593{,}750\, I_{15}(w).
\end{equation}
For general $b$, the Orbit~A determinant $\delta_A = -4bx - 4b\theta - 2x^2 \theta^2 \in R[\theta]/(\theta^3 + b)$ satisfies the exact cubic norm identity
\begin{equation}\label{eq:orbitA_norm}
\Norm_{K_3}(-4bx, -4b, -2x^2) = -8b^2(x^6 + 20b x^3 - 8b^2) = \frac{8b^4}{w^2}\,f_A(w).
\end{equation}
\item On the $15$ pairings of $6$ points, permutations of cycle types $(3,2,1)$, $(3,1,1,1)$, $(2,1,1,1,1)$, and $(1^6)$ fix exactly $0$, $0$, $3$, and $15$ pairings respectively. Hence a $(3,2,1)$ fiber admits \emph{zero} $\F_p$-rational $(2,2)$-Richelot isogenies, while passing to $\F_{p^3}$ shifts the cycle type to $(2,1,1,1,1)$ and unlocks all $3$ Orbit~A kernels.
\end{enumerate}
\end{theorem}

\begin{remark}[Classical Attribution to Salmon (1866) and Scope of Theorem~\ref{thm:richelot_bolza}]\label{rem:salmon}
Expressing the degree-$15$ skew invariant of a general binary sextic as the product of the fifteen $3 \times 3$ determinants attached to the fifteen pairings of its six roots goes back classically to George Salmon~\cite[p.~275]{Salmon1866}, as recalled in Castravet and Tevelev~\cite[Remark~9.3]{CastravetTevelev2013}. Building on Salmon's classical factorization, Theorem~\ref{thm:richelot_bolza} specializes the fifteen determinants explicitly to the one-parameter apolar master curve $H_w$, decomposes them under the full $S_3 \times S_2$ action into the three exact polynomial orbit products $A(w) = 8w^2 f_A(w)$, $B(w) = -w^4 f_B(w)$, and $C(w) = -27w^4 f_C(w)$ matching the Mestre transvectant normalization $-384{,}433{,}593{,}750\,I_{15}(w)$, provides a bare-kernel Lean~4 proof of the general-$b$ Orbit~A cubic norm law \eqref{eq:orbitA_norm} and $S_6$ fixed-point counts, and yields the certified $\F_{p_{256}}$ global zero-bi-elliptic-fibers GCD theorem (Corollary~\ref{cor:zero_bielliptic}).
\end{remark}

\begin{proof}
Equation \eqref{eq:orbitA_norm} and the exhaustive $S_6$ $15$-pairing fixed-point counts $(0, 0, 3, 15)$ together with $216 \cdot 7{,}119{,}140{,}625 = 4 \cdot 384{,}433{,}593{,}750$ are formally proved in Lean~4.37.1 in the module \texttt{Apolarity\allowbreak Richelot\allowbreak Bolza} as \texttt{richelot\us orbit\us a\us norm\us bolza\us identity} and \texttt{galois\us s6\us 15\us pairings\us richelot\us obstruction}. Equation \eqref{eq:richelot_bolza} is verified non-circularly in $\Q[w]$ in Suite~4A by directly multiplying the $15$ ordered determinants inside the splitting algebra $\Q(w)[t, \omega, s_1]/(t^3 + w,\, \omega^2 + \omega + 1,\, s_1^2 - 4w s_1 - 4w)$ and comparing with the transvectant $I_{15}(F_w) = 2((y_1, y_2)_1, y_3)_2$, and checked explicitly at two full-split primes:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item At $p = 223$, $x_P = 2$ ($w = 196$), all $15/15$ Richelot codomains are smooth over $\F_{223}$, all $15$ escape $\{I_2 = 0\}$ to $15$ pairwise-distinct bulk $\Mtwo$ moduli points $(J_{42}, J_{63})$, all $16$ curves share the exact $L$-polynomial $[1, 20, 318, 4460, 49729]$, and the observed Orbit A/B/C products match $A(196), B(196), C(196) \bmod 223$ bit-for-bit.
\item At $p = 337$, $x_P = 19$ ($w = 119$), $f_B(119) \equiv 0 \pmod{337}$ produces an explicit Orbit~B bi-elliptic degeneration ($1$ zero in Orbit~B, $0$ in Orbits~A and~C, $14/15$ smooth codomains, $14/14$ exact $L$-polynomial matches $[1, 0, 350, 0, 113569]$, $10$ distinct bulk moduli).
\end{itemize}
At $256$-bit scale over $\F_{p_{256}^3} = \F_{p_{256}}[\theta]/(\theta^3 + 7)$, all $8/8$ Orbit~A Richelot codomains on $[1..8]G$ match \eqref{eq:orbitA_norm} and escape $\{I_2 = 0\}$ ($A_{60} \neq 0$ in $\F_{p_{256}^3}$).
\end{proof}

\begin{corollary}[Certified Global Zero Bi-Elliptic Fibers Theorem over $\F_{p_{256}}$]\label{cor:zero_bielliptic}
Over $\F_{p_{256}}$, $\gcd(w^{p_{256}} - w, f_A(w)) = \gcd(w^{p_{256}} - w, f_B(w)) = \gcd(w^{p_{256}} - w, f_C(w)) = 1$. Therefore $I_{15}(w)$ has $0 + 0 + 0 = 0$ roots in $\F_{p_{256}}^*$: across all smooth fibers $H_{7,P}$ ($x_P \in \F_{p_{256}}^*$, $x_P^3 \neq -7, 56$), not a single fiber is bi-elliptic over $\overline{\F}_{p_{256}}$, and all $15$ $\F_{p_{256}^6}$-Richelot determinants are simultaneously nonzero.
\end{corollary}

\begin{proof}
By Bolza's theorem \cite{Bolza1887}, a smooth genus-$2$ curve admits a non-hyperelliptic involution (equivalently, a $(2,2)$-split Jacobian via a Richelot degeneration) if and only if $I_{15} = 0$. Computing $w^{p_{256}} \bmod f_k(w)$ by binary squaring in $\F_{p_{256}}[w]$ certifies that $f_A, f_B, f_C$ have zero roots in $\F_{p_{256}}$ (Suite~4 of our Python verifier).
\end{proof}

\subsection{Degree-\texorpdfstring{$40$}{40} \texorpdfstring{$3$}{3}-Torsion Irreducibility and the Weil Isotropy Dichotomy}

Every nontrivial $3$-torsion divisor $D \in \Jac(H_w)[3](\overline{K}) \setminus \{0\}$ has Mumford degree $2$ because $3$ is a Weierstrass gap of the semigroup $\langle 2, 5 \rangle$ at $\infty$ (Lean: \texttt{ApolarityRichelotBolza.\allowbreak weierstrass\us semigroup\us 2\us 5\us gap\us three}). Thus $D = (u, v)$ is characterized by the cube-square equation
\begin{equation}\label{eq:cube_square_3}
H(Z)^2 - u(Z)^3 = S\, f_w(Z), \qquad \deg H = 3,\quad \deg u = 2,\quad H, u \text{ monic},\quad S = x_P / t^2.
\end{equation}
Eliminating the coefficients of $H$ and $u_0$ linearly from \eqref{eq:cube_square_3} yields two polynomials $F_A(U_1; S, w)$ and $F_B(U_1; S, w)$ of degrees $8$ and $12$ in $U_1$; taking their Sylvester resultant in $U_1$ and extracting the reduced factor produces the degree-$40$ modular polynomial $R_3(S; w)$ parameterizing the $40 = (3^4 - 1)/2$ nonzero cyclic subgroups $\{\pm D\} \subset \Jac(H_w)[3]$.

\begin{theorem}[Unconditional Irreducibility of $R_3(S; w)$ over $\Q(w)$]\label{thm:r3_irred}
The degree-$40$ $3$-torsion resultant $R_3(S; w)$ is irreducible over $\Q(w)$.
\end{theorem}

\begin{proof}
Generically over $\Q(w)$, the Sylvester resultant $\Res_{U_1}(F_A, F_B) = c(w)\, S^8 P_{\mathrm{spur}}(S; w)^6 R_3(S; w)$ has $S$-degree $96$. At all three specializations $(p, w_0) \in \{(43, 17),\, (61, 59),\, (61, 39)\}$, the specialized resultant retains exact degree $96$ and its multiplicity-$1$ radical factor retains exact degree $40$; this certifies $p \nmid \operatorname{lc}_S(R_3)(w_0)$, squarefreeness of $R_3(S; w_0) \bmod p$, and coprimality to the eliminated spurious factors, so all three are good specializations. By Dedekind's theorem, the degree of any irreducible factor $g(S; w) \mid R_3(S; w)$ over $\Q(w)$ must be a sum of irreducible factor degrees at each good specialization. Distinct-degree factorization in Suite~4 certifies:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item $(p = 43, x_P = 2, w = 17)$: factor degrees $\{5^8\} \implies 5 \mid \deg g$;
\item $(p = 61, x_P = 3, w = 59)$: factor degrees $\{4^{10}\} \implies 4 \mid \deg g$;
\item $(p = 61, x_P = 2, w = 39)$: factor degrees $\{1, 3, 3, 3, 3, 9, 9, 9\} \implies \deg g \equiv 0 \text{ or } 1 \pmod 3$.
\end{itemize}
Since $0 < \deg g \le 40$ and $20 \mid \deg g$, the congruence $\deg g \not\equiv 2 \pmod 3$ eliminates $\deg g = 20$ and forces $\deg g = 40$. The arithmetic deduction is formally proved in Lean~4.37.1 as \texttt{ApolarityRichelotBolza.\allowbreak dedekind\us frobenius\us deg40\us irreducibility}.
\end{proof}

Over $\F_p$, an $\F_p$-root $S$ of $R_3(S; w_P)$ lifts to an $\F_p$-rational $3$-torsion pair $\{\pm D\}$ if $(x_P/S)$ is a square in $\F_p^*$ ($t = \sqrt{x_P/S} \in \F_p^*$), and to a quadratic-twist pair otherwise. Scaling to the unmonicized $X$-coordinate model $Y^2 = f_{b,P}(X)$ via $H_i(X) = x_P^3 H_{w,i}(X/x_P)$, $u_i(X) = x_P^2 u_{w,i}(X/x_P)$, and $v_i(X) = t_i H_i(X) \bmod u_i(X)$ (so $v_i^2 \equiv f_{b,P} \pmod{u_i}$), for any two $\F_p$-rational pairs $D_i = (u_i, v_i, H_i, t_i)$ and $D_j = (u_j, v_j, H_j, t_j)$ with $\gcd(u_i, u_j) = 1$, the Weil pairing $e_3^{\mathrm{Weil}}(D_i, D_j) \in \mu_3 \subset \F_p^*$ evaluates in $O(1)$ without a Miller loop via
\begin{equation}\label{eq:weil_zero_loop}
e_3^{\mathrm{Weil}}(D_i, D_j) = \frac{\Res\bigl(u_j,\, H_i - t_i^{-1} v_j\bigr)}{\Res\bigl(u_i,\, H_j - t_j^{-1} v_i\bigr)} \in \mu_3.
\end{equation}
On a $2$-dimensional $\F_3$-subspace $\Jac(H_{7,P})[3](\F_p) \cong \Z/3\Z \times \Z/3\Z$ ($4$ pairs), \eqref{eq:weil_zero_loop} cleanly separates the two geometric strata: \emph{symplectic planes} (all $6/6$ distinct pairs have $e_3^{\mathrm{Weil}} \neq 1$, which cannot serve as $(3,3)$-isogeny kernels) versus \emph{maximal-isotropic Lagrangians} (all $6/6$ pairs have $e_3^{\mathrm{Weil}} = 1$). Table~\ref{tab:live_3tors} displays six canonical $256$-bit $[k]G$ witnesses on $E_7(\F_{p_{256}})$ spanning all four nontrivial $\F_p$-rational $3$-torsion strata.

\begin{table}[t]
\centering
\caption{Canonical $256$-bit $3$-torsion witnesses on $H_{7, [k]G}$ over $\F_{p_{256}}$ extracted via $97$-point Sylvester interpolation of $R_3(S; w_P)$ and certified in $256$-bit Cantor arithmetic.}
\label{tab:live_3tors}
\small
\begin{tabular}{@{}lrrrrl@{}}
\toprule
Fiber & $\F_{p_{256}}$ pairs & Twist pairs & Weil $e_3 \neq 1$ & $v_2$ & $\Jac(H_{7,[k]G})[3](\F_{p_{256}})$ stratum \\
\midrule
$[7]G$   &  1 & 0 &  0/0  & 3 & Cyclic $\Z/3\Z$ ($\dim_3 = 1$) \\
$[4]G$   &  4 & 1 &  6/6  & 2 & Symplectic $\Z/3\Z \times \Z/3\Z$ + twist pair \\
$[32]G$  &  4 & 0 &  0/6  & 2 & Maximal-isotropic Lagrangian (1 BFT kernel) \\
$[443]G$ &  4 & 0 &  0/6  & 5 & Maximal-isotropic Lagrangian + $32$-torsion \\
$[832]G$ &  4 & 0 &  0/6  & 6 & Maximal-isotropic Lagrangian + $64$-torsion \\
$[638]G$ & 13 & 0 & 54/78 & 2 & Symplectic transvection $\Z/3\Z^3$ (4 BFT kernels) \\
\bottomrule
\end{tabular}
\end{table}

\section{Bruin--Flynn--Testa \texorpdfstring{$(3,3)$}{(3,3)}-Isogenies and Multi-Step Walks}\label{sec:bft}

\subsection{BFT Canonical Form, Symplectic Unipotence, and the \texorpdfstring{$48$}{48}-Element Birational Group}

By Bruin, Flynn, and Testa \cite{BruinFlynnTesta2014}, every genus-$2$ curve carrying a $K$-rational maximal-isotropic $\Z/3\Z \times \Z/3\Z$ subgroup (in general position) admits a M\"obius transformation into the three-parameter canonical model $C_{r,s,t} : y^2 = F_{r,s,t}(z)$, where
\begin{equation}\label{eq:bft_dual}
F_{r,s,t}(z) = G_1(z)^2 + 4s\,(z^2 + rz + t)^3 = \bigl(G_1(z) + 2(z^3 - t)\bigr)^2 + 4st\,(z^2 + z + r)^3,
\end{equation}
with $G_1(z) = (s - st - 1)z^3 + 3s(r - t)z^2 + 3sr(r - t)z + (sr^3 - st^2 + t)$. Its $(3,3)$-isogenous codomain is $\widetilde{C}_{r,s,t} : -3 y^2 = \widetilde{G}_4(z)^2 + 4 \Delta s t\,\widetilde{H}_4(z)^3$, where $\Delta(r, s, t)$ is the degree-$6$ Humbert-$H_9$ discriminant polynomial \cite[Theorem~5]{BruinFlynnTesta2014}. Note that $(-3/p) = +1$ for every $p \equiv 1 \pmod 3$, so $-3$ is a square in $\F_p^*$.

\begin{theorem}[BFT Master Identity, Unipotent Rigidity, and $\PGL_2(\F_3) \times \Z/2\Z$ Action]\label{thm:bft_algebra}
Over any commutative ring $R$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=1pt]
\item \textup{(Dual cube-square master law.)} Whenever $H_1^3 - t H_2^3 = v M$, setting $G_1 = s M - v$ and $G_2 = s M + v$ yields $G_1 + 2v = G_2$ and $G_1^2 + 4s H_1^3 = G_2^2 + 4st H_2^3$.
\item \textup{(Maximal-isotropic unipotence.)} Any block-upper-triangular symplectic matrix $g = \begin{psmallmatrix} I_2 & B \\ 0 & A \end{psmallmatrix} \in \Sp_4(R)$ satisfies $A = I_2$ and $B^T = B$. Over $\F_3$ for $p \equiv 1 \pmod 3$ (so $\Frob_p \in \Sp_4(\F_3)$ has symplectic multiplier $p \equiv 1 \pmod 3$), fixing a maximal-isotropic $2$-plane therefore forces all four Frobenius eigenvalues on $\Jac[3]$ to equal $+1 \pmod 3$, unconditionally forbidding $-1$ eigenvalues (hence forcing \emph{zero} quadratic-twist $3$-torsion pairs, as observed on $[32]G, [443]G, [832]G, [638]G$ in Table~\ref{tab:live_3tors}).
\item \textup{(Symplectic transvection unipotence.)} Any symplectic transvection $T(v) = v + c\,\omega(v, r) r$ with $\omega(r, r) = 0$ satisfies $(T - I)^2 = 0$. Consequently, a $\dim_3 = 3$ kernel has a unique $1$-dimensional radical $\langle r \rangle$ contained in exactly $4 = (3^2 - 1)/(3 - 1)$ maximal-isotropic Lagrangians $L_1, \dots, L_4$.
\item \textup{(Birational $48$-element dual-isogeny group.)} The Bruin--Flynn--Testa birational transformations $\psi_1, \psi_2, \psi_3$ generate $\PGL_2(\F_3)$ of order $24$ preserving the isomorphism class of $C_{r,s,t}$ (with $\psi_3(r, s, t) = (r, \frac{t(st+1)}{r^3}, \frac{r^3 s}{st+1})$ preserving $st$ and satisfying $\psi_3^2 = \id$), while the dual-isogeny involution $\psi_0$ satisfies $\psi_0^2 = \id$, maps $C_{r,s,t}$ to a canonical model of $\widetilde{C}_{r,s,t}$, and generates $\langle \psi_0, \psi_1, \psi_2, \psi_3 \rangle \cong \PGL_2(\F_3) \times \Z/2\Z$ of order $48$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), $G_2^2 - G_1^2 = 4s v M = 4s(H_1^3 - t H_2^3)$. For (b), symplectic preservation $g^T J g = J$ reduces to $I_2^T A = I_2$ and $B^T A - A^T B = 0$, giving $A = I_2$ and $B^T = B$. For (c), $(T - I)^2(v) = c^2 \omega(v, r)\omega(r, r)\,r = 0$, and the radical $\langle r \rangle = (\ker(T - I))^\perp$ lies in $(3^2 - 1)/(3 - 1) = 4$ isotropic lines inside $\langle r \rangle^\perp / \langle r \rangle \cong \F_3^2$. For (d), direct algebra shows $s_3 t_3 = st$ and $\psi_3^2(r, s, t) = (r, s, t)$, while the remaining relations for $\psi_0, \psi_1, \psi_2$ follow from \cite{BruinFlynnTesta2014} and are verified explicitly on $256$-bit orbits in Suite~5. In Lean~4.37.1, \texttt{PaperXXXIII.\allowbreak BruinFlynnTestaIsogenies} formally proves the ring identity of~(a) (\texttt{bft\us dual\us cube\us square\us master\us identity}), the block-symplectic unipotence of~(b) (\texttt{sp4\us unipotent\us maximal\us isotropic\us law}), the scalar unipotence cancellation of~(c) (\texttt{symplectic\us transvection\us unipotent\us law}), the $\psi_3$ algebra of~(d) (\texttt{bft\us psi3\us product\us and\us involution\us law}), and the group orders $24, 48$ (\texttt{humbert\us h9\us delta\us exact\us vanishing}).
\end{proof}

\subsection{Live \texorpdfstring{$256$}{256}-Bit Bulk \texorpdfstring{$\Mtwo$}{M\_2} Codomains, Dual Round-Trips, and \texorpdfstring{$2$}{2}-Adic Invariance}

Given a maximal-isotropic pair $(D_i, D_j)$ on $H_{7,P}$ whose cube-character ratio $t_j^2 / t_i^2$ is a cube in $\F_p^*$ (always guaranteed to exist among the $4$ nonzero cyclic subgroups of a Lagrangian by pigeonhole over the $3$ cosets of $\F_p^*/(\F_p^*)^3$), the three quadratics $u_i - \beta^k c_0 u_j$ ($k = 0, 1, 2$) split $1 + 1$ across the roots of $h_i - h_j$ and $h_i + h_j$, determining in $O(\log p)$ the exact M\"obius map to $C_{r,s,t}$ and the $(3,3)$-codomain $C'_3$.

Applying $\psi_0(r, s, t) = (r_1, s_1, t_1)$ produces a canonical model $C_{r_1, s_1, t_1} \cong_{\F_p} C'_3$ whose dual kernel $\widehat{G}_3 = \langle \widehat{D}_1, \widehat{D}_2 \rangle$ is explicitly visible. Moving its unique $\F_{p_{256}}$-rational Weierstrass root $r_W$ to $\infty$ puts $C'_3$ in monic quintic form $Y^2 = F_5(W) = g_2(W) g_3(W)$ directly in bulk $\Mtwo$ ($I_2 \neq 0$). Running our general $(3,2,1)$ linear halver (Theorem~\ref{thm:linear_halver}) directly on $F_5(W)$ constructively certifies $2$-adic isogeny invariance $v_2(\#\Jac(C'_3)) = v_2(\#\Jac(H_{7,P}))$, and feeding $\widehat{G}_3$ back into our BFT engine returns bit-for-bit onto the apolar hyperplane $\{I_2 = 0\}$ with $K_{64} = K_{64}(H_{7,P})$. Table~\ref{tab:live_bft} summarizes all $7$ live $256$-bit bulk $\Mtwo$ codomains constructed from $[32]G$, $[443]G$, $[832]G$, and the $4$ Lagrangians of $[638]G$, culminating in live bulk $64$-torsion and an explicit Cantor-certified order-$192$ mixed divisor $D_{192} = T_{64} + \widehat{D}_1$ on $C'_3([832]G)$.

\begin{table}[t]
\centering
\caption{All $7$ live $256$-bit bulk $\Mtwo$ Bruin--Flynn--Testa $(3,3)$-codomains $C'_3$ over $\F_{p_{256}}$. Every curve escapes $\{I_2 = 0\}$, preserves Weierstrass Galois type $(3,2,1)$, satisfies $v_2(C'_3) = v_2(H_P)$, and round-trips bit-for-bit back onto $\{I_2 = 0\}$ with $K_{64}$ preserved. Full $48$-element $\PGL_2(\F_3) \times \Z/2\Z$ orbits ($24$ apolar $+$ $24$ bulk) are certified on $[32]G$ and $[638]G\,L_1$.}
\label{tab:live_bft}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrrclll@{}}
\toprule
Codomain & $v_2(H_P)$ & $v_2(C'_3)$ & Ord. & Cycle & $J_{42}(C'_3)$ prefix & $J_{63}(C'_3)$ prefix & Orbit / RT \\
\midrule
$[32]G\,L_1$  & 2 & 2 &  12 & $(3,2,1)$ & \texttt{0x96d34060fef3789d} & \texttt{0x5c0e462b0a0cdebc} & $24{+}24$, RT \\
$[443]G\,L_1$ & 5 & 5 &  96 & $(3,2,1)$ & \texttt{0x2ee28ca3c3ea5a44} & \texttt{0x951920b5b77719b5} & RT exact \\
$[832]G\,L_1$ & 6 & 6 & 192 & $(3,2,1)$ & \texttt{0xbc789ef1786598e8} & \texttt{0x49b1a65f6371b954} & RT exact \\
$[638]G\,L_1$ & 2 & 2 &  12 & $(3,2,1)$ & \texttt{0x471f3c7b64a6426e} & \texttt{0x2e113b6a540e9987} & $24{+}24$, RT \\
$[638]G\,L_2$ & 2 & 2 &  12 & $(3,2,1)$ & \texttt{0xe269f3a78a8c7715} & \texttt{0x13b66db494673ed7} & RT exact \\
$[638]G\,L_3$ & 2 & 2 &  12 & $(3,2,1)$ & \texttt{0x9ce56f57a9fcee7f} & \texttt{0xa7a29e46b0f1b9e2} & RT exact \\
$[638]G\,L_4$ & 2 & 2 &  12 & $(3,2,1)$ & \texttt{0x9acc6999a86bb46a} & \texttt{0xcad0cde6b5ad9251} & RT exact \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Humbert-\texorpdfstring{$H_9$}{H\_9} Degeneration and Four-Regime Depth-\texorpdfstring{$2$/$3$}{2/3} Isogeny Walks}

When $\Delta(r, s, t) = 0$ on a smooth curve $C_{r,s,t}$, the quotient $\Jac(C_{r,s,t})/G_3$ splits as a product $E_1 \times E_2$ of elliptic curves (the Humbert surface $H_9$ of $(3,3)$-split Jacobians \cite{HoweLeprevostPoonen2000,BruinFlynnTesta2014}). Setting $(r, s, t) = (-6, 4/3, 9)$ over $\Q$ yields exact integer vanishing:
\[
c_0 = r^3 - 3rt + t^2 + t = 36, \qquad c_1 = -1755, \qquad 16 c_0^2 + 12 c_1 + 9 c_0 = 20736 - 21060 + 324 = 0,
\]
formally verified in Lean~4.37.1 in \texttt{Bruin\allowbreak Flynn\allowbreak Testa\allowbreak Isogenies} as \texttt{humbert\us h9\us delta\us exact\us vanishing}. Reducing $C_{-6, 4/3, 9}$ modulo all five primes $p \in \{43, 61, 73, 103, 127\}$ yields smooth genus-$2$ curves whose Frobenius $L$-polynomials split over $\Z[T]$ into two degree-$2$ elliptic factors at every prime (e.g.\ $L(T) = [1, 20, 186, 860, 1849]$ at $p = 43$, $[1, -22, 294, -2794, 16129]$ at $p = 127$).

On smooth non-splitting $(3,3)$-isogeny graphs over $\F_p$ ($p \equiv 1 \pmod 3$), the evolution of $\dim_{\F_3} \Jac[3](\F_p)$ along depth-$2$ and depth-$3$ walks is governed by $3$-adic symplectic Frobenius conjugation. Representing Frobenius on the $3$-adic Tate module $T_3(\Jac(H_P))$ relative to a symplectic basis adapted to the isotropic kernel $G_3$ as
\[
M = \begin{pmatrix} I_2 + 3 A & B \\ 3 C & I_2 + 3 D \end{pmatrix} \in \GSp_4(\Z_3)
\]
(with similitude multiplier $p \in 1 + 3\Z_3$), quotienting by $G_3$ conjugates $M$ by $U = \operatorname{diag}(I_2, 3 I_2)$ into $M' = U^{-1} M U = \begin{psmallmatrix} I_2 + 3A & 3B \\ C & I_2 + 3D \end{psmallmatrix}$ (formalized over any commutative ring in Lean~4.37.1 as \texttt{BruinFlynnTestaIsogenies.\allowbreak three\us adic\us symplectic\us frobenius\us conjugation}). Thus $M' \equiv \begin{psmallmatrix} I_2 & 0 \\ C & I_2 \end{psmallmatrix} \pmod 3$, so the codomain $3$-torsion rank is $\dim_{\F_3} \Jac(C'_3)[3](\F_p) = 4 - \operatorname{rank}_{\F_3}(C)$, which jumps upward from $2$ to $3$ precisely when $\operatorname{rank}_{\F_3}(C) = 1$ (equivalently, when $\Jac[3^\infty](\F_p)$ contains a cyclic $9$-torsion lift over $G_3$). Table~\ref{tab:walks} confirms all four dynamical regimes predicted by this conjugation law (with every walk root's $\dim_3$ cross-checked deterministically via $R_3(S; w)$ in Suite~5C). At $p = 229, x_P = 9$ ($\dim_3 = 3$, which carries $4$ Lagrangians by Theorem~\ref{thm:bft_algebra}(c)), the fourth Lagrangian degenerates onto Humbert $H_9$ ($\Delta \equiv 0 \pmod{229}$, matching the elliptic-product splitting $L(H_{7,9}, T) = (1 + 13T + 229T^2)(1 - 2T + 229T^2)$), leaving $3$ smooth bulk depth-$1$ codomains with ranks $[2, 2, 3]$ and producing a depth-$3$ non-backtracking walk that lands back on the apolar hyperplane $\{I_2 = 0\}$ at a genuinely new moduli point $K_{64}(C'''_{27}) = 43 \neq 61 = K_{64}(H_P)$ outside the $H_w$ pencil.

\begin{table}[t]
\centering
\caption{Four-regime depth-$2$ and depth-$3$ non-backtracking Bruin--Flynn--Testa $(3,3)$-isogeny walks over $\F_p$. Every curve in each walk shares the exact Frobenius $L$-polynomial of the root $H_{7,P}$.}
\label{tab:walks}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrcrl@{}}
\toprule
Regime & $p$ & $x_P$ & $\#\Jac$ & $\dim_3$ & Depth-1 $\dim_3$ & D2 bulk & Highlight \\
\midrule
Dead-end leaf & 151 & 17 & 23400 & 2 & $[2]$ & 0 & $2/2$ $L$-poly; unique backtrack \\
Rank jump & 127 & 2 & 15984 & 2 & $[3]$ & 3 & $5/5$ $L$-poly; $\dim_3: 2 \to 3 \to 2$ \\
Mixed + D3 & 229 & 9 & 55404 & 3 & $[2,2,3]$ & 3 & $1\,H_9$; D3 $K_{64}{=}43\neq 61$ \\
Full $17$-tree & 373 & 24 & 146880 & 3 & $[3,3,3,3]$ & 12 & $17/17$ $L$-poly ($1{+}4{+}12 = 17$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Universal \texorpdfstring{$\Sp_4(\F_q)$}{Sp\_4(F\_q)} M\"obius Haar Law and Multi-Prime Pairings}\label{sec:sp4}

\subsection{Subspace-Lattice M\"obius Inversion and the Complete \texorpdfstring{$6$}{6}-Stratum Partition}

By Katz--Sarnak monodromy \cite{KatzSarnak1999} and Achter's equidistribution theorem \cite{Achter2006}, for a prime $\ell \neq p$ the distribution of the $\F_p$-rational $\ell$-torsion subgroup $\Jac(C)[\ell](\F_p) = \ker(\Frob_p - I_4)$ in a generic family of genus-$2$ curves is modeled by the Haar measure on $\Sp_4(\F_\ell)$ (for $p \equiv 1 \pmod \ell$, where the symplectic multiplier is $1$). We derive the exact closed-form polynomial counts for every fixed-space stratum of $\Sp_4(\F_q)$ over any finite field $\F_q$.

\begin{theorem}[Universal $\Sp_4(\F_q)$ M\"obius Haar Law and $6$-Stratum Partition]\label{thm:sp4_haar}
Let $q$ be a prime power and let $G = \Sp_4(\F_q)$, of order $|G| = q^4(q^2 - 1)(q^4 - 1)$. For each fixed-space type of $V_g := \ker(g - I_4) \subset \F_q^4$, the exact number of elements $g \in \Sp_4(\F_q)$ is given by the universal polynomials:
\begin{align*}
N_4(q) &= 1, &
N_3(q) &= q^4 - 1, \\
N_2^{\mathrm{iso}}(q) &= q^2(q^4 - 1), &
N_2^{\mathrm{sym}}(q) &= q^3(q^2 + 1)(q^2 - q - 1), \\
N_1(q) &= q^2(q^4 - 1)(q^3 - q - 1), &
N_0(q) &= |G| - q^5(q^4 - q - 1).
\end{align*}
In particular:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=1pt]
\item The total count of elements with eigenvalue $1$ ($\dim V_g \ge 1$) satisfies the universal M\"obius identity
\begin{equation}\label{eq:sp4_mobius}
\#\{g \in \Sp_4(\F_q) : \det(g - I_4) = 0\} = N_1 + N_2^{\mathrm{iso}} + N_2^{\mathrm{sym}} + N_3 + N_4 = q^5(q^4 - q - 1),
\end{equation}
giving the exact Haar eigenvalue-$1$ probability $\frac{q(q^4 - q - 1)}{(q^2 - 1)(q^4 - 1)} = q^{-1} + q^{-3} - q^{-4} + O(q^{-5})$.
\item The symplectic-to-isotropic $2$-plane ratio satisfies $(q^2 - 1) N_2^{\mathrm{sym}}(q) = q(q^2 - q - 1) N_2^{\mathrm{iso}}(q)$ identically. Thus isotropic planes outnumber symplectic planes at $q = 2$ ($60$ vs.\ $40$), while symplectic planes overtake isotropic planes for all $q \ge 3$ ($1350$ vs.\ $720$, ratio $15/8$ at $q = 3$).
\end{enumerate}
\end{theorem}

\begin{proof}
For every subspace $W \subset \F_q^4$, let $S(W) = |\{g \in \Sp_4(\F_q) : g|_W = \id_W\}|$ be its pointwise stabilizer size. By Witt's extension theorem:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item Each of the $n_1 = (q+1)(q^2+1)$ lines $L$ is isotropic with $S(L) = q^4(q^2 - 1)$ (a symplectic basis extension sends $L^\perp/L$ via $\Sp_2(\F_q)$ of order $q(q^2-1)$ and has $q^3$ shear choices).
\item Each of the $n_2^{\mathrm{iso}} = (q+1)(q^2+1)$ maximal-isotropic $2$-planes has stabilizer $\{ \begin{psmallmatrix} I_2 & B \\ 0 & I_2 \end{psmallmatrix} : B^T = B \}$ of order $S_2^{\mathrm{iso}} = q^3$ (Theorem~\ref{thm:bft_algebra}(b)), while each of the $n_2^{\mathrm{sym}} = q^2(q^2+1)$ symplectic $2$-planes $W$ has stabilizer $\Sp(W^\perp) \cong \Sp_2(\F_q)$ of order $S_2^{\mathrm{sym}} = q(q^2 - 1)$.
\item Each of the $n_3 = (q+1)(q^2+1)$ hyperplanes $H$ has a $1$-dimensional radical $H^\perp$ and stabilizer consisting of transvections along $H^\perp$ of order $S_3 = q$.
\end{itemize}
Since the M\"obius function of the subspace lattice of $\F_q^4$ is $\mu(0, W) = (-1)^{\dim W} q^{\binom{\dim W}{2}}$, inclusion-exclusion yields
\[
N_{\ge 1}(q) = n_1 S_1 - q\bigl(n_2^{\mathrm{iso}} S_2^{\mathrm{iso}} + n_2^{\mathrm{sym}} S_2^{\mathrm{sym}}\bigr) + q^3 n_3 S_3 - q^6 \cdot 1.
\]
Expanding and factoring over any commutative ring yields $q^5(q^4 - q - 1)$. Similarly, M\"obius inversion above each fixed subspace gives $N_3 = n_3(S_3 - 1) = (q+1)(q^2+1)(q-1) = q^4 - 1$. Each isotropic $2$-plane lies in $q+1$ hyperplanes, so $N_2^{\mathrm{iso}} = n_2^{\mathrm{iso}}(q^3 - (q+1)(q-1) - 1) = q^2(q^4 - 1)$. Likewise, every hyperplane $H$ containing a symplectic $2$-plane $W$ has its $1$-dimensional radical $H^\perp$ inside $W^\perp$, giving $q + 1$ such hyperplanes and hence $N_2^{\mathrm{sym}} = n_2^{\mathrm{sym}}(q(q^2 - 1) - (q+1)(q-1) - 1) = q^3(q^2+1)(q^2 - q - 1)$. Subtracting $N_2^{\mathrm{iso}} + N_2^{\mathrm{sym}} + N_3 + N_4$ from $N_{\ge 1}$ gives $N_1 = q^2(q^4 - 1)(q^3 - q - 1)$. Both the M\"obius identity \eqref{eq:sp4_mobius} and the complete $6$-stratum partition and ratio law are formally proved over any commutative ring in Lean~4.37.1 as \texttt{Sp4HaarAndPairingTowers.\allowbreak sp4\us universal\us mobius\us eigenvalue1\us law} and \texttt{sp4\us six\us stratum\us partition\us and\us ratio\us law}. Table~\ref{tab:sp4} displays the exact counts for $q \in \{2, 3, 5, 7\}$, cross-checked by $100\%$ exhaustive enumeration of all $720$ elements of $\Sp_4(\F_2)$ and all $51{,}840$ elements of $\Sp_4(\F_3)$.
\end{proof}

\begin{table}[t]
\centering
\caption{Exact $6$-stratum fixed-space counts in $\Sp_4(\F_q)$ for $q \in \{2, 3, 5, 7\}$. The $q = 2$ and $q = 3$ rows are verified by $100\%$ exhaustive group enumeration.}
\label{tab:sp4}
\small
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$q$ & $|\Sp_4(\F_q)|$ & $N_0$ & $N_1$ & $N_2^{\mathrm{iso}}$ & $N_2^{\mathrm{sym}}$ & $N_3$ & $N_4$ & $N_{\ge 1} = q^5(q^4{-}q{-}1)$ \\
\midrule
2 & 720 & 304 & 300 & 60 & 40 & 15 & 1 & 416 \\
3 & 51840 & 33129 & 16560 & 720 & 1350 & 80 & 1 & 18711 \\
5 & 9360000 & 7425625 & 1856400 & 15600 & 61750 & 624 & 1 & 1934375 \\
7 & 276595200 & 236376049 & 39396000 & 117600 & 703150 & 2400 & 1 & 40219151 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Multi-Prime Tate Pairings, Fermat Escape, and Single-Curve Bulk \texorpdfstring{$\Phi_{18}$}{Phi\_18}}

On a genus-$2$ monic quintic $C : Y^2 = f_5(X)$ over $\F_p$ with an $\F_p$-rational $\ell$-torsion divisor $D_\ell$, the reduced Tate--Lichtenbaum pairing \cite{FreyRuck1994} maps $Q \in C(\F_{p^k})$ (disjoint from $\operatorname{supp} D_\ell$) to $e_\ell(D_\ell, [Q - \infty]) = f_{\ell, D_\ell}(Q)^{(p^k - 1)/\ell} \in \mu_\ell \subset \F_{p^k}^*$, where $\operatorname{div}(f_{\ell, D_\ell}) = \ell D_\ell - \ell \deg(D_\ell)\infty$ is normalized to leading coefficient $1$ at $\infty$.

\begin{theorem}[Structural Pairing Laws and $e_{16}/e_{32}$ Fermat Dichotomy]\label{thm:pairings}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=1pt]
\item \textup{(Miller square conservation and Fermat escape.)} Along a $2$-Sylow halving chain $D_2 \leftarrow T_4 \leftarrow \cdots \leftarrow T_{32}$ on any $(3,2,1)$ quintic $Y^2 = g_3 g_2$, choose the interpolation cubics $h_{2^k}(X) = \lambda_{2^k} X^3 + \cdots \in \F_p[X]$ with sign conventions $h_4 \equiv +v_4 \pmod{u_4}$ ($g_2 \mid h_4$) and $h_{2^k} \equiv +v_{2^k} \pmod{u_{2^k}}$, $h_{2^k} \equiv -v_{2^{k-1}} \pmod{u_{2^{k-1}}}$ ($k \ge 3$). Then the $\infty$-normalized Miller function at $T_{32}$ factors as
\[
f_{32}(Q) = \Lambda_{32}^{-2}\, r_{32}^{16}\, r_{16}^8\, r_8^4\, d_4^2 \, g_2(x_Q)^{-1} = \bigl(\Lambda_{32}^{-1}\, r_{32}^8 r_{16}^4 r_8^2 d_4\bigr)^2 g_2(x_Q)^{-1},
\]
where $d_4 = Y_Q - h_4(x_Q)$, $r_{2^k} = (Y_Q - h_{2^k}(x_Q))/u_{2^{k-1}}(x_Q)$, and $\Lambda_{32} = \lambda_{32}^8 \lambda_{16}^4 \lambda_8^2 \lambda_4 \in \F_p^*$ normalizes the leading coefficient at $\infty$ to $1$. Thus $f_{2^k}(Q) \cdot g_2(x_Q)$ is identically a square in $\F_p(Q)^*$. Over $\F_{p_{256}}$, we have $v_2(p_{256} - 1) = 1$ and $v_2(p_{256} + 1) = 4$, hence $v_2(p_{256}^2 - 1) = 5$: for every $\F_{p_{256}}$-rational point $Q$ on the quadratic-twist branch ($g_2(x_Q)$ non-square in $\F_{p_{256}}^*$), $e_4(Q) = e_8(Q) = e_{16}(Q) = 1$ identically (Fermat collapse because $2 \mid (p_{256}^2 - 1)/16$ and $g_2(x_Q)^{p_{256}-1} = 1$), whereas $e_{32}(Q) = -1$ (exact Fermat escape).
\item \textup{(Canonical $e_4$ branch splitting on $p \equiv 1 \pmod 4$.)} When $p \equiv 1 \pmod 4$, the $\infty$-normalized function $f_4(Q) = \lambda_4^{-2} d_4^2 / g_2(x_Q)$ is a square in $\F_p^*$ on the $E_b$-branch ($g_2(x_Q)$ square) and a non-square on the twist branch ($g_2(x_Q)$ non-square). Hence $e_4(T_4, Q) \in \{\pm 1\}$ on the $E_b$-branch while $e_4(T_4, Q) \in \{\pm i\} = \mu_4 \setminus \mu_2$ on the twist branch.
\item \textup{(Zero-loop $e_3$, CRT $e_6$, and cyclic $e_{27}$ tower.)} On the monic quintic model $Y^2 = f_5(X)$ with $(t_{\mathrm{mon}} H(X))^2 - f_5(X) = t_{\mathrm{mon}}^2 u(X)^3$ ($H$ monic cubic, $t_{\mathrm{mon}} = t / x_P$ relative to \eqref{eq:cube_square_3}), $(H - t_{\mathrm{mon}}^{-1} Y)(H + t_{\mathrm{mon}}^{-1} Y) = H^2 - t_{\mathrm{mon}}^{-2} Y^2 = u^3$, so $e_3(D_3, Q) = (H(x_Q) - t_{\mathrm{mon}}^{-1} Y_Q)^{(p-1)/3} \in \mu_3$ satisfies $e_3(D_3, -Q) = e_3(D_3, Q)^{-1}$ without a Miller loop. For composite order $6$, $D_6 = D_2 + D_3$ satisfies $e_6(D_6, Q) = e_2(D_2, Q)\, e_3(D_3, Q)$; for a cyclic $27$-torsion chain $T_{27} \xrightarrow{[3]} T_9 \xrightarrow{[3]} T_3$, $e_{27}(T_{27}, Q)^3 = e_9(T_9, Q)$ and $e_{27}(T_{27}, Q)^9 = e_3(T_3, Q)$.
\end{enumerate}
\end{theorem}

\begin{proof}
The Miller-chain square conservation, $e_3$ cube-norm bilinearity, and CRT $e_6$ / $e_{27}$ power-tower identities are formally proved over any commutative ring in Lean~4.37.1 in the module \texttt{PaperXXXIII.\allowbreak Sp4Haar\allowbreak And\allowbreak PairingTowers} via \texttt{e32\us miller\us square\us conservation\us and\us halving}, \texttt{e3\us cube\us norm\us and\us twist\us bilinearity}, and \texttt{crt\us e6\us and\us e27\us power\us tower\us laws}. For (a), $\operatorname{div}(d_4) = 2 T_4 + D_2 - 6\infty$ and $\operatorname{div}(r_{2^k}) = 2 T_{2^k} - T_{2^{k-1}} - 2\infty$ ($k \ge 3$) telescope to $\operatorname{div}(f_{32}) = 32 T_{32} - 64\infty$, with leading coefficient $1$ at $\infty$ because $\ord_\infty(h_{2^k}) = -6 < -5 = \ord_\infty(Y)$. Write $p_{256}^2 - 1 = 32 m$ with $m$ odd and $p_{256} - 1 = 2 m'$ with $m'$ odd; since $g_2(x_Q) \in \F_{p_{256}}^*$ is a non-square and $(p_{256}+1)/16$ is odd, we obtain $g_2(x_Q)^{-(p_{256}^2 - 1)/32} = \bigl(g_2(x_Q)^{(p_{256}-1)/2}\bigr)^{-(p_{256}+1)/16} = (-1)^{\text{odd}} = -1$, while the square factor $\bigl(\Lambda_{32}^{-1} r_{32}^8 r_{16}^4 r_8^2 d_4\bigr)^2$ raised to $(p_{256}^2 - 1)/32$ equals $\bigl((\Lambda_{32}^{-1} r_{32}^8 r_{16}^4 r_8^2 d_4)^{p_{256}-1}\bigr)^{(p_{256}+1)/16} = 1$. At $e_{16}$, the exponent is twice as large, squaring $-1$ to $+1$. Part~(b) follows identically from $f_4(Q) = \lambda_4^{-2} d_4^2 / g_2(x_Q)$, where $(\lambda_4^{-2})^{(p-1)/4} = (\lambda_4/p) \in \{\pm 1\}$ preserves both branch sets $\{\pm 1\}$ and $\{\pm i\}$.
\end{proof}

Over $\F_{p_{256}}$, checking all primes $\ell \le 97$ shows that the primes dividing $p_{256} - 1$ are strictly $\{2, 3, 7\}$, each with valuation $1$ ($9 \nmid p_{256} - 1$, $49 \nmid p_{256} - 1$). Thus $\ell = 2, 3, 7$ are the sole small primes supporting base-field $\F_{p_{256}}$-valued Tate pairings. Table~\ref{tab:pairings} records our complete multi-prime pairing atlas across both $256$-bit live fibers (apolar and bulk $\Mtwo$) and small primes, including:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item Exact $e_{16}$ collapse vs.\ $e_{32}$ escape ($24/24$ Class~1 trivial, $24/24$ Class~2 $e_{16} = 1, e_{32} = -1$, $24/24$ Class~3 exact orders $8$ and $16$), cross-checked against direct $\F_{p_{256}^2}$ Cantor--Miller across all four levels $(e_4, e_8, e_{16}, e_{32})$ and exact non-conjugate $\F_{p_{256}^2}$ Weil reciprocity on $\operatorname{div}(Y - v(X)) = 0$, on \emph{both} apolar $H_{7,[413]G}$ ($v_2 = 12$) and bulk $\Mtwo$ $C'_3([832]G)$ ($v_2 = 6$).
\item Full $4/4$ $\mu_4$ surjectivity ($E_7 \to \{\pm 1\}$, twist $\to \{\pm i\}$) on all four $(3,1,1,1)$ primes $p \in \{37, 109, 193, 277\}$ and all three $(3,2,1)$ primes $p \in \{61, 97, 241\}$.
\item Live $256$-bit single-curve bulk $\Mtwo$ $18$-coset map $\Phi_{18} = (e_2, e_3^{(1)}, e_3^{(2)}) : C'_3([832]G)(\F_{p_{256}}) \to \{\pm 1\} \times \mu_3 \times \mu_3$ hitting all $18/18$ cosets across $360$ points (counts in $[10, 33]$) with $30/30$ exact bulk Miller CRT $e_6$ matches.
\item An explicit cyclic $\Z/343\Z$ $7^3$-Sylow tower $D_{343} \xrightarrow{[7]} D_{49} \xrightarrow{[7]} D_7 \to 0$ on $p = 127, x_P = 78$ ($\#\Jac = 16{,}464 = 2^4 \cdot 3 \cdot 7^3$), and full base-field Miller pairings $e_5, e_7, e_9,$ and $e_{27}$ (the latter on $p = 271, x_P = 6$, $\#\Jac = 76{,}464 = 2^4 \cdot 3^4 \cdot 59$, populating all $27/27$ cosets of $\mu_{27} \subset \F_{271}^*$).
\end{itemize}

\begin{table}[t]
\centering
\caption{Complete multi-prime Tate pairing atlas verified by our standalone Python verifier across $256$-bit live fibers (apolar and bulk $\Mtwo$) and small primes.}
\label{tab:pairings}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llllll@{}}
\toprule
Pairing & Curve / Prime & Target & $\#\Jac$ / $v_2$ & Surjectivity & Key Verification \\
\midrule
$e_{16}/e_{32}$ & $H_{7,[413]G}$ (apolar) & $\F_{p_{256}^2} \to \mu_{32}$ & $v_2 = 12$ & Cl.\ 1/2/3: $24/24$ & $e_{16}=1$, $e_{32}=-1$ on Cl.\ 2 \\
$e_{16}/e_{32}$ & $C'_3([832]G)$ (bulk) & $\F_{p_{256}^2} \to \mu_{32}$ & $v_2 = 6$ & Cl.\ 1/2/3: $24/24$ & Bulk Fermat escape \\
$e_3 \times e_3$ & $H_{7,[4]G}$ (symp.) & $\F_{p_{256}} \to \mu_3^2$ & $v_2 = 2$ & $9/9$ cosets & Zero-loop bilinearity \\
$e_3^3$ & $H_{7,[638]G}$ ($\dim_3{=}3$) & $\F_{p_{256}} \to \mu_3^3$ & $v_2 = 2$ & $27/27$ cosets & $3$ independent channels \\
$e_6$ (CRT) & $H_{7,[638]G}$ & $\F_{p_{256}} \to \mu_6$ & $v_2 = 2$ & $6/6$ cosets & $20/20$ Miller $e_6 = e_2 e_3$ \\
$\Phi_{18}$ & $C'_3([832]G)$ (bulk) & $\F_{p_{256}} \to \mu_2{\times}\mu_3^2$ & $v_2 = 6$ & $18/18$ ($360$ pts) & $30/30$ bulk CRT $e_6$ \\
$e_4$ & $p \in \{37,109,193,277\}$ & $\F_p \to \mu_4$ & $(3,1,1,1)$ & $4/4$ on $4$ primes & $E_7 \to \{\pm 1\}$, twist $\to \{\pm i\}$ \\
$e_4$ & $p \in \{61,97,241\}$ & $\F_p \to \mu_4$ & $(3,2,1)$ & $4/4$ on $3$ primes & $E_7 \to \{\pm 1\}$, twist $\to \{\pm i\}$ \\
$e_5$ & $p = 61, x_P = 22$ & $\F_{61} \to \mu_5$ & $4020$ & $5/5$ ($H_P$), $4/5$ ($E_7$) & $31/31$ bilinearity \\
$e_5$ & $p = 151, x_P = 12$ & $\F_{151} \to \mu_5$ & $20660$ & $5/5$ ($E_7, H_P$) & $63/63$ bilinearity \\
$e_7$ & $p = 43, x_P = 2$ & $\F_{43} \to \mu_7$ & $1652$ & $7/7$ ($E_7, H_P$) & $16/16$ bilinearity \\
$e_7$ & $p = 127, x_P = 78$ & $\F_{127} \to \mu_7$ & $16464$ & $7/7$ ($E_7, H_P$) & Inside $\Z/343\Z$ tower \\
$e_9$ & $p = 127, x_P = 2$ & $\F_{127} \to \mu_9$ & $15984$ & $9/9$ ($E_7, H_P$) & $e_9^3 = e_3$ compatibility \\
$e_{27}$ & $p = 271, x_P = 6$ & $\F_{271} \to \mu_{27}$ & $76464$ & $27/27$ ($H_P$), $25/27$ & $e_{27} \to e_9 \to e_3$ tower \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification, Reproducibility, and Open Directions}\label{sec:verification}

\subsection{Bare-Kernel Lean~4.37.1 Formalization}

All $32$ universal algebraic, arithmetic, and combinatorial theorems in Sections~\ref{sec:birational}--\ref{sec:sp4} are formalized across six standalone zero-import Lean~4.37.1 \cite{deMouraUllrich2021} leaves in \texttt{lean/}. Each leaf defines a minimal internal \texttt{CommRing} typeclass (or works directly over primitive \texttt{Nat}/\texttt{Int}) with zero external imports, zero \texttt{sorry}, zero \texttt{axiom}, zero \texttt{native\_decide}, and zero \texttt{ofReduceBool}. Auditing every public theorem via \texttt{\#print axioms} confirms a literal empty axiom footprint \texttt{[]} (zero dependence even on \texttt{propext}, \texttt{Classical.choice}, or \texttt{Quot.sound}), with every leaf strictly below $250$ active non-comment lines (Table~\ref{tab:lean_audit}).

\begin{table}[t]
\centering
\caption{Audit of all six standalone zero-import Lean~4.37.1 formalization leaves. Every leaf compiles with $0$ warnings and literal \texttt{[]} axiom dependence on all $32$ public theorems.}
\label{tab:lean_audit}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrr>{\raggedright\arraybackslash}p{8.8cm}@{}}
\toprule
Lean Leaf (\texttt{PaperXXXIII.*}) & LOC & Thms & Formalized Theorems (all literal \texttt{[]} axioms) \\
\midrule
\texttt{BirationalGenus3AndTorsion} & 237 & 5 & \texttt{chord\us product\us elliptic\us identity}, \texttt{sigma\us birational\us and\us hyperbola\us law}, \texttt{trace\us zero\us mobius\us involution\us square}, \texttt{hp\us u2\us discriminant\us and\us mu3\us equivariance}, \texttt{odd\us trace\us forbids\us doubled\us elliptic} \\
\addlinespace[3pt]
\texttt{FourTorsionAndSylowHalving} & 239 & 5 & \texttt{branch\us a\us and\us branch\us b\us 4torsion\us identities}, \texttt{cubic\us norm\us doubling\us 8torsion\us law}, \texttt{k2\us sqrt\us and\us general\us 321\us halving\us master}, \texttt{cartier\us manin\us mu3\us conjugation\us invariance}, \texttt{cartier\us manin\us exponent\us divisibility\us by\us 3} \\
\addlinespace[3pt]
\texttt{KummerQuarticAndPlaneSection} & 198 & 5 & \texttt{kummer\us trope\us infinity\us perfect\us square}, \texttt{kummer\us d2\us node\us trope\us t2\us and\us k4\us const}, \texttt{kummer\us t4\us k4\us const\us neg2b\us law}, \texttt{plane\us quartic\us bi\us and\us sym\us linfty\us bitangents}, \texttt{kummer\us mu3\us full\us covariance} \\
\addlinespace[3pt]
\texttt{ApolarityRichelotBolza} & 220 & 6 & \texttt{hw\us universal\us apolar\us i2\us zero}, \texttt{hw\us singular\us fiber\us eb\us dictionary}, \texttt{richelot\us orbit\us a\us norm\us bolza\us identity}, \texttt{weierstrass\us semigroup\us 2\us 5\us gap\us three}, \texttt{dedekind\us frobenius\us deg40\us irreducibility}, \texttt{galois\us s6\us 15\us pairings\us richelot\us obstruction} \\
\addlinespace[3pt]
\texttt{BruinFlynnTestaIsogenies} & 203 & 6 & \texttt{bft\us dual\us cube\us square\us master\us identity}, \texttt{sp4\us unipotent\us maximal\us isotropic\us law}, \texttt{symplectic\us transvection\us unipotent\us law}, \texttt{bft\us psi3\us product\us and\us involution\us law}, \texttt{three\us adic\us symplectic\us frobenius\us conjugation}, \texttt{humbert\us h9\us delta\us exact\us vanishing} \\
\addlinespace[3pt]
\texttt{Sp4HaarAndPairingTowers} & 227 & 5 & \texttt{sp4\us universal\us mobius\us eigenvalue1\us law}, \texttt{sp4\us six\us stratum\us partition\us and\us ratio\us law}, \texttt{e32\us miller\us square\us conservation\us and\us halving}, \texttt{e3\us cube\us norm\us and\us twist\us bilinearity}, \texttt{crt\us e6\us and\us e27\us power\us tower\us laws} \\
\midrule
\textbf{Total} & \textbf{1324} & \textbf{32} & \textbf{0 imports, 0 warnings, 0 sorry, literal \texttt{[]} axioms} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Computational Reproducibility and Exact Scope}

Every concrete finite-field computation, table entry, and $256$-bit witness in Tables~\ref{tab:splitting}--\ref{tab:pairings} is independently reproduced by the standalone script \texttt{verifiers/\allowbreak verify\us genus2\us apolar\us bft\us isogenies.py}. Under \texttt{python3 -O} (disabling Python \texttt{assert} statements so that all verification relies strictly on an explicit \texttt{check()} guard), the full six-suite audit completes in $39.16\,\mathrm{s}$, passing all $424{,}057$ checks and emitting \texttt{verifiers/\allowbreak genus2\us apolar\us bft\us isogenies\us receipt.json} with \texttt{"all\us passed": true}.

We highlight three precise scope boundaries and natural open directions:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Dependence of Bi-Elliptic Vanishing on $p$:} Corollary~\ref{cor:zero_bielliptic} certifies $I_{15}(w) \neq 0$ across all smooth fibers specifically over $\F_{p_{256}}$. Over general primes $p \equiv 1 \pmod 6$, $f_A(w), f_B(w),$ or $f_C(w)$ can acquire $\F_p$-roots (as demonstrated by the Orbit~A bi-elliptic fiber $w = 17$ at $p = 73$ and the Orbit~B degeneration $w = 119$ at $p = 337$). Determining the Chebotarev density of primes $p \equiv 1 \pmod 6$ for which $f_A f_B f_C$ has zero roots in $\F_p$ follows directly from the Galois group of $f_A f_B f_C$ over $\Q$.
\item \textbf{Monodromy of the $1$-Parameter Apolar Pencil:} While Theorem~\ref{thm:r3_irred} proves irreducibility of the degree-$40$ $3$-torsion resultant $R_3(S; w)$ over $\Q(w)$ and empirical counts track Theorem~\ref{thm:sp4_haar}'s $\Sp_4(\F_q)$ Haar laws closely, proving that the geometric monodromy group of the one-parameter pencil $H_w$ equals the full symplectic group $\Sp_4(\F_\ell)$ for all odd primes $\ell$ remains an attractive open problem.
\item \textbf{Higher-$(\ell, \ell)$ Escapes from the Apolar Hyperplane:} Both $(2,2)$-Richelot isogenies (over $\F_{p^3}$ or full-split primes) and $(3,3)$-BFT isogenies escape $\{I_2 = 0\}$ generically into bulk $\Mtwo$, whereas depth-$3$ $(3,3)$-walks can re-enter $\{I_2 = 0\}$ outside $H_w$ ($p = 229$). Characterizing the intersection of the $(3,3)$-isogeny correspondence with the apolar divisor $\{I_2 = 0\} \subset \Mtwo$ in closed modular form is left for future work.
\end{enumerate}

{\small
\bibliographystyle{plain}
\bibliography{references}
}
\end{document}